\documentclass[11pt,reqno]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb}
\usepackage[final,expansion=false]{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\input{glyphtounicode}
\InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\hypersetup{
  pdftitle={Sums of cables of fibered knots in topological concordance},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Conc}{\mathcal{C}}
\newcommand{\ConcQ}{\mathcal{C}_{\Q}}
\newcommand{\cs}{\mathbin{\#}}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ang}{ang}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\id}{id}

\title{Sums of cables of fibered knots in topological concordance}
\author{Fereydoun Memarzanjany}
\email{F\_Memarzanjany@outlook.com}
\date{1 January 2027}

\begin{document}
\raggedbottom
\setlength{\emergencystretch}{1em}

\begin{abstract}
Suppose a sum of nontrivial cables of fibered knots, allowing unknot companions, bounds a locally flat disk in an integral homology ball. We prove that the summands partition into blocks of size one or two, each with algebraically slice sum. In a pair the cabling products $ab$ are opposite, both $2$, or both $-2$. A finite nilpotent cover of an infinite cyclic cover and an equivariant signature give three consequences in topological concordance. We obtain another proof of linear independence of nontrivial algebraic knots. For any fibered knot of nonsquare determinant the $(c,1)$-cables with odd $c\ge 3$ are linearly independent. For the figure-eight knot these cables are rationally slice. Finally, for any nontrivial L-space knot $K$ and odd $|q|\ge 3$, $C_{2,q}(K)$ is not concordant to $T_{2,q}\cs C_{2,-1}(K)$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A sum of knots can have vanishing classical concordance invariants even when no terms obviously cancel. For cables of fibered knots we show that a slice disk imposes a much more local form of cancellation. One can group the terms in singles and pairs so that the Seifert form of each group is metabolic. Moreover, the twists of the two cables in a pair are constrained. The key is to detect separating curves on the fiber that ordinary first homology cannot see.

Write $D^2$ for the closed unit disk and $D^2_R$ for the disk of radius $R$. Let $K\subset S^3$ be an oriented tame knot and $\iota_K\colon S^1\times D^2_2\hookrightarrow S^3$ an orientation-preserving zero-framed closed tubular neighborhood, where $S^1=\{z\in\C:|z|=1\}$ and $D^2_2=\{w\in\C:|w|\le 2\}$ carry their standard complex orientations, $\iota_K(z,0)$ parametrizes $K$, and $\iota_K(z,1)$ has linking number zero with $K$ in $S^3$. For coprime integers $a\ge 2$ and $b$, the \emph{$(a,b)$-cable} $C_{a,b}(K)$ is the oriented knot parametrized by $z\mapsto \iota_K(z^a,z^b)$. It winds $a$ times longitudinally in the direction of $K$ and has linking number $b$ with $K$. When $K$ is the unknot $U$, $C_{a,b}(U)$ is the torus knot $T_{a,b}$, which is trivial if and only if $|b|=1$.

Let $-K$ denote the reversed mirror image of $K$. If $r\colon S^3\to S^3$ is an orientation-reversing homeomorphism, then $\tilde\iota_K(\zeta,w)=r(\iota_K(\bar\zeta,w))$ is an orientation-preserving zero-framed tubular neighborhood of $-K$. Reversing the orientation of $r(C_{a,b}(K))$ via $z\mapsto\bar z$ sends $z$ to $r(\iota_K(\bar z^a,\bar z^b))=\tilde\iota_K(z^a,z^{-b})$, yielding the identity
\begin{equation}\label{eq:mirror}
  -C_{a,b}(K)=C_{a,-b}(-K).
\end{equation}

We work with oriented topological four-manifolds and properly embedded locally flat surfaces. The manifolds downstairs are compact and connected. Covers need not be compact. An \emph{integral homology ball} (respectively, a \emph{rational homology ball}) is a compact connected oriented four-manifold $B$ with boundary $\partial B=S^3$ and $\wt H_*(B;\Z)=0$ (respectively, $\wt H_*(B;\Q)=0$). Two oriented knots $J_0,J_1\subset S^3$ are \emph{topologically concordant} if there exists a properly embedded locally flat oriented annulus $A\subset S^3\times[0,1]$ with $\partial A=(J_0^{\mathrm{rev}}\times\{0\})\sqcup(J_1\times\{1\})$, where $\mathrm{rev}$ reverses the knot orientation only. The incoming ambient boundary has the opposite orientation. Thus excising a tube of a spanning arc joins the ends to give $J_1\cs -J_0$. The cut annulus is a disk, and the complement of the tube is an integral homology ball, which suffices here. Indeed its boundary is the connected sum of the two end spheres, and Mayer--Vietoris for reattaching $D^3\times[0,1]$ along $S^2\times[0,1]$ gives acyclicity (an end sphere meets the arc once). We use the usual concordance group convention that the zero class consists of slice knots \cite[Definition~2.2 and following discussion]{Cha07}. We denote by $\Conc$ the abelian group of oriented knots in $S^3$ modulo topological concordance. The integral homology ball obstructions below apply, in particular, to ordinary topological and smooth concordance.

If a companion $K$ is topologically slice, deleting an open four-ball around an interior point of a slice disk for $K$ produces a locally flat concordance annulus $A\subset S^3\times[0,1]$ from $U$ to $K$. Choose a trivialization of the oriented normal disk bundle $(S^1\times[0,1])\times D^2_2$ of $A$ with linking number zero at the unknot end. Such a choice is possible by twisting along $S^1$. The linking numbers of the end knots with a parallel annulus agree, since capping $A$ by end Seifert surfaces gives a null-homologous two-cycle whose intersection with that parallel is their difference. Hence the other end is zero-framed as well, and its submanifold $\{(z^a,s,z^b):z\in S^1,\;s\in[0,1]\}$ is a concordance from $T_{a,b}$ to $C_{a,b}(K)$; hence $C_{a,b}(K)\cs -T_{a,b}$ is slice. Cancelling pairs $J\cs -J$ provide another source of slice sums. When every companion is fibered (allowing the unknot, fibered by meridian disks), our main theorem shows that every relation in an integral homology ball decomposes into blocks of at most two summands at the level of algebraic concordance. Recall that a knot in $S^3$ is \emph{algebraically slice} if some Seifert surface of genus $g$ has a subgroup of rank $g$ in its first integral homology on which the Seifert form vanishes. Saturation in the integral lattice preserves vanishing and gives a direct summand.

\begin{theorem}\label{thm:main}
Let $J_i=C_{a_i,b_i}(K_i)$, $i\in I$, be a finite family of nontrivial knots, with $a_i\ge 2$ and $\gcd(a_i,b_i)=1$, whose companions $K_i$ are fibered, possibly trivial. If the connected sum $\cs_{i\in I}J_i$ bounds a locally flat disk in an integral homology ball, then $I$ is a disjoint union of subsets $\beta$ of cardinality one or two such that $\cs_{i\in\beta}J_i$ is algebraically slice for every $\beta$, and
\[
  a_ib_i=-a_jb_j \qquad\text{or}\qquad a_ib_i=a_jb_j=\pm 2 \qquad\text{whenever }\beta=\{i,j\}\text{ has two elements.}
\]
\end{theorem}

\subsection*{Algebraic knots}
An \emph{algebraic knot} is the link of an irreducible complex plane curve germ at an isolated singular point (or the unknot for a smooth germ). According to \cite[Problem~1.39, Remark~(1)]{BKR26}, Rudolph \cite{Ru76} asked about independence in knot cobordism without specifying a category. The problem list of Baykur, Kirby, and Ruberman asks whether nontrivial algebraic knots are linearly independent in smooth concordance \cite[Problem~1.39(a)]{BKR26} and in topological concordance \cite[Problem~1.39(b)]{BKR26}.

\begin{corollary}\label{cor:algebraic}
The nontrivial algebraic knots are linearly independent in $\Conc$. More generally, no nontrivial integral linear combination of distinct nontrivial algebraic knots bounds a locally flat disk in an integral homology ball.
\end{corollary}

Litherland \cite[Theorems~1 and~3]{Li79} proved independence of positive torus knots and a one-versus-sum result for algebraic knots. Livingston and Melvin \cite[Proposition, pp.~179--180]{LM83} exhibited a nontrivial algebraically slice combination. Hedden, Kirk, and Livingston \cite[Theorems~1--3]{HKL12} used Casson--Gordon theory to detect such combinations. Conway, Kim, and Politarczyk \cite[Theorem~1.1 and Corollary~1.2]{CKP23} proved independence for large families by twisted Blanchfield pairings.

The preprint contributed by Renxun Huang on 22 December 2026 \cite[Theorem~1.1]{Hu26} already states the topological and smooth independence results. Its argument uses twisted Blanchfield pairings and Fourier analysis. Its disclosure credits AI with the text. Its Proposition~2.2 also implies the uniqueness in Lemma~\ref{lem:jump}, since equal jumps give a difference invariant under rotations of every order, in particular of order $d>m(P)$ in its notation. We give a direct reconstruction. A separate Lean~4 development for the smooth statement was deposited on 28 December 2026 \cite{Me26}. We claim no priority for ordinary concordance in Corollary~\ref{cor:algebraic}. The argument here treats arbitrary integral homology balls via Theorem~\ref{thm:main}.

\subsection*{Rationally slice knots}
A knot in $S^3$ is \emph{rationally slice} if it bounds a locally flat disk in some rational homology ball; equivalently, it vanishes under the natural homomorphism $\psi_{\mathrm{top}}\colon\Conc\to\ConcQ$ to the topological rational concordance group \cite[Definition~2.2 and following discussion]{Cha07}. By Kawauchi's construction \cite[Corollary~2.4 and construction in Section~4]{Ka09} (see also \cite[p.~1366, Lemma~2.1 and Remark~2.2]{ASL23}), the strongly negative amphichiral figure-eight knot $4_1$ is rationally slice, while in $\Conc$ it has order two. Indeed it is negative amphichiral and the proof of~\eqref{eq:blocks} for a single fibered knot gives a Seifert metabolizer for any hypothetical slice disk (only the capped page and Lemma~\ref{lem:lagrange} are needed), contradicting its nonsquare determinant $5$. In the smooth category, Hom, Kang, Park, and Stoffregen \cite[arXiv version, Theorems~1.1 and~1.3]{HKPS22} proved using involutive knot Floer homology that the cables $C_{c,-1}(4_1)$ with $c\ge 3$ odd are smoothly linearly independent; because $4_1$ is negative amphichiral ($-4_1=4_1$), equation~\eqref{eq:mirror} gives $-C_{c,-1}(4_1)=C_{c,1}(4_1)$, so the cables $C_{c,1}(4_1)$ are likewise smoothly linearly independent. Whether $\ker\psi_{\mathrm{top}}$ contains any element of infinite order in topological concordance was asked by Hom, Kang, and Park \cite[Question~1.4]{HKP25} and by Lee \cite[Question~3]{Lee24}, and, excluding $c=1$, we interpret Lee's odd-cabling question as asking whether the odd cables $C_{c,1}(4_1)$ have infinite order in $\Conc$ \cite[Question~6]{Lee24}.

\begin{corollary}\label{cor:rational}
Let $K\subset S^3$ be a fibered knot whose determinant $|\Delta_K(-1)|$ is not an integer square. Then the knots $C_{c,1}(K)$ with $c\ge 3$ odd are linearly independent in $\Conc$, and no nontrivial integral linear combination of them bounds a locally flat disk in an integral homology ball. When $K=4_1$, each $C_{c,1}(4_1)$ is rationally slice, so $\ker(\psi_{\mathrm{top}}\colon\Conc\to\ConcQ)$ contains a free abelian subgroup of countably infinite rank.
\end{corollary}

\subsection*{Cables of L-space knots}
For fibered knots $K$ and $J$ (possibly trivial), an integer $a\ge 2$, and distinct integers $q_1\ne q_2$ coprime to $a$, define
\begin{equation}\label{eq:P-knot}
  P(K,J,a,q_1,q_2)=C_{a,q_1}(K)\cs -C_{a,q_2}(K)\cs C_{a,q_2}(J)\cs -C_{a,q_1}(J).
\end{equation}
The satellite splitting of Livingston and Melvin \cite[Section~2]{LM83} shows that these knots are algebraically slice. In the Witt class of the Blanchfield pairing the pattern terms cancel for each $q_r$ and the companion terms depend only on the winding $a$ (see also \cite[after Corollary~1.3]{HP26}). Here an L-space knot means a knot admitting positive surgery to a Heegaard Floer L-space, a rational homology sphere whose hat Floer homology has rank equal to the order of its first homology group. The polynomial and fiberedness arguments also apply to mirrors. Hom and Park \cite[Corollary~1.3 and Proposition~1.4]{HP26} proved nonribbonness in several families. For example, when $K$ is a nontrivial L-space knot, $J=U$, $a=2$, and both $q_r$ are negative, the ordinary knot Floer complex is locally equivalent to that of the unknot despite nonribbonness. They asked whether there exists a nontrivial L-space knot $K$ and an integer $q<-1$ such that $C_{2,q}(K)$ is smoothly concordant to $T_{2,q}\cs C_{2,-1}(K)$ \cite[Question~1.5]{HP26}. (For $C_{2,q}(K)$ to be a knot, $q$ must be odd, so $q\le -3$.)

\begin{corollary}\label{cor:cables}
Let $K$ and $J$ be fibered knots, possibly trivial, such that $\Delta_K(t)\Delta_J(t)$ has a root of odd multiplicity on the unit circle. Let $a\ge 2$, let $q_1\ne q_2$ be integers coprime to $a$, and assume $\{q_1,q_2\}\ne\{1,-1\}$ when $a=2$. Then $P(K,J,a,q_1,q_2)$ has infinite order in $\Conc$, and no positive multiple bounds a locally flat disk in an integral homology ball. Every nontrivial L-space knot $K$ satisfies the root condition with $J=U$; consequently, for every nontrivial L-space knot $K$ and every odd integer $q$ with $|q|\ge 3$, $C_{2,q}(K)$ is not topologically concordant to $T_{2,q}\cs C_{2,-1}(K)$.
\end{corollary}

In particular, the answer to Hom and Park's question \cite[Question~1.5]{HP26} is negative. Special cases of Corollary~\ref{cor:cables} were established earlier by Hedden, Kirk, and Livingston \cite[Theorems~2 and~3]{HKL12} for the trefoil and suitable parameters and by Zhang \cite[Theorem~2]{Zh23} in the smooth category for nontrivial L-space knots when $a=2$ and $q_1,q_2>3$ are distinct primes. The exclusion $\{q_1,q_2\}=\{1,-1\}$ when $a=2$ is forced by the arithmetic of this obstruction. This obstruction does not decide whether $C_{2,1}(K)$ and $C_{2,-1}(K)$ can be concordant.

\subsection*{Outline of the proof}
Let $X$ be the exterior of a locally flat disk for $J=\cs_{i\in I}J_i$ in an integral homology ball. Its boundary $M=\partial X$ is the zero-framed surgery on $J$, which fibers over $S^1$ with closed fiber $\wh F$ assembled from a punctured sphere $\Sigma$ and one connected subsurface $F_i$ for each summand $J_i$ (Section~\ref{sec:model}). Because $J_i=C_{a_i,b_i}(K_i)$ is a cable, $F_i$ contains a surface $Q_i$ in the Seifert-fibered cable space on which the inverse return map $\tau$ has order $|a_ib_i|$ and has angular displacement across the outer collar of $-1/(a_ib_i)$, while permuting the $a_i$ copies of the companion fiber in a single cycle.

In the infinite cyclic cover $X_\infty$, the restriction image $P_F=\im(H^1(X_\infty;F)\to H^1(\wh F;F))$ is a $\tau^*$-invariant Lagrangian subspace by Milnor duality (Section~\ref{sec:disk}). The diagonal scalars in $F^I$ preserving $P_F$ form a unital subalgebra determined by a partition $\pi$ of $I$ whose rational blocks are algebraically slice, and for every sufficiently large prime $\ell$ the mod-$\ell$ partition coincides with $\pi$ (Section~\ref{sec:labels}). Although the outer collar core $\partial_i=\partial F_i$ is a product of commutators in $\pi_1(F_i)$ and vanishes in $A=H_1(X_\infty;\F_\ell)$, its symplectic bivector $\eta_i\in\Lambda^2 A$ survives whenever $\{i\}$ is not a singleton block. Because $H^2(X_r;\F_\ell)=0$ for $\ell$-power cyclic covers $X_r$, $\pi_1(X_r)$ surjects onto a central extension of $A\rtimes\Z$ by the invariant bivector space $C\subseteq\Lambda^2 A$, producing a regular cover $W\to X_r$ in which $\partial_i$ has central holonomy $z_i=(0,\kappa\eta_i)$ (Section~\ref{sec:cover}). Composing $z_i$ with a suitable $\ell$-power of a return lift yields a deck transformation $g$ whose boundary action preserves a real Lagrangian subspace, so its equivariant signature vanishes (Section~\ref{sec:signature}). Cutting along all outer and inner collar circles and applying the holomorphic Lefschetz fixed point formula isolates all fixed-point contributions at $\partial_i$ and at most one opposite-label partner $\partial_j$, while the $a_k$-fold cyclic permutation identically cancels every companion fiber regardless of its monodromy. Comparing cotangent differences forces $a_ib_i$ and $a_jb_j$ to be opposite or both equal to $\pm 2$ (Section~\ref{sec:proof}).

\section{Methodology}\label{sec:methodology}

This is an AI-assisted project. Project records attribute problem selection, scope, attribution requirements and coordination to Fereydoun Memarzanjany. The proofs and exposition were developed extensively by AI tools. These attributions describe the recorded division of work and do not certify human verification.

\subsection*{Division of roles and model disclosures}
The project used OpenAI GPT-6.3 and Anthropic Claude Opus~5.6 in developing the proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:cables}. A Claude Opus~5.6 review suggested the algebraic knot application and the $(3,1)$-cable example. Subsequent consolidation developed them into Corollaries~\ref{cor:algebraic} and~\ref{cor:rational}. Separate Claude Opus~5.6 and OpenAI GPT-6.3 Astra sessions checked earlier versions, including the treatment of half-collars, unknot fibers and signature jumps. Google Gemini~4 Carbon (high reasoning setting) prepared a unified draft, reviewed the argument and literature, and adapted the algebraic Lean files. OpenAI GPT-6.3 Astra (maximum reasoning setting) then reviewed that draft, checked references and finite examples, and proposed a revision, including corrections to the orientation and spectral calculations and to the Lean adaptation. A separate session with the same Astra model and setting checked that revision, its references, examples and algebraic statements, and proposed the present clarifications. These last changes have not been independently reviewed.

\subsection*{Supporting material and limits of verification}
The proofs do not depend on numerical experiments or formal verification. Claude Opus~5.6 produced an auxiliary Lean~4.37.1 development, \texttt{HomParkCore}, with cotangent identities, a conditional partition argument from prescribed line sums, the four-slot multiplicity contradiction and a related polarized trace identity. The latter uses a single scalar intertwining relation. It does not prove the generalized-eigenspace argument in Lemma~\ref{lem:sigma}. An earlier OpenAI GPT-6.3 Astra development, \texttt{CableForms}, concerns a different linear-algebra argument. Separate private work on a locally flat formulation of algebraic knot independence and on the $(2,1)$-cable of the figure-eight knot is not used here. Neither auxiliary development formalizes the passage from a disk to the algebraic data or proves a topological theorem here.

Claude Opus~5.6 also performed exploratory numerical trace comparisons. OpenAI GPT-6.3 Astra checked the recovery procedure in Lemma~\ref{lem:jump} using exact fractions for the $1{,}393$ admissible nonempty sequences with final product at most $225$, and tested the final divisibility criterion for signed products of absolute value $2$ to $32$ prime to $\ell\in\{3,5,7,11,13\}$ with $M/\ell\in\{1,\ell,\ell^3\}$. These are checks on examples. The associated scripts, logs and auxiliary Lean files are private project materials. No public archive for them is asserted. The separate smooth development in \cite{Me26} is publicly linked there.

\section{Proofs of the corollaries}\label{sec:cor}

Write $e(u)=\exp(2\pi i u)$ for $u\in\R$. Given an oriented knot $J\subset S^3$ with Seifert matrix $V$ of size $2g\times 2g$ and $\lambda=e(x)\in S^1$, let $\sigma_J(\lambda)=\sign\big((1-\lambda)V+(1-\bar\lambda)V^{\mathsf{T}}\big)\in\Z$ denote the Levine--Tristram signature. We normalize $\Delta_J(t^{-1})=\Delta_J(t)$ and $\Delta_J(1)=1$. For every $\lambda\in S^1\setminus\{1\}$ that is not a root of the symmetrized Alexander polynomial $\Delta_J(t)$, the Hermitian matrix $(1-\lambda)V+(1-\bar\lambda)V^{\mathsf{T}}$ is nondegenerate of even rank $2g$, so $\sigma_J(\lambda)$ is an even integer. At $1$ the matrix is zero and the two limiting signatures coincide by complex conjugation. Define the normalized signature jump at $\lambda=e(x)$ by
\[
  j_J(e(x))=\frac{1}{2}\Big(\lim_{\varepsilon\to 0^+}\sigma_J(e(x+\varepsilon))-\lim_{\varepsilon\to 0^+}\sigma_J(e(x-\varepsilon))\Big)\in\Z.
\]
The jump function is additive under connected sum, negated by knot inversion and supported on unit-circle roots of $\Delta_J$. For an algebraically slice knot the half-rank subgroup gives an isotropic complex subspace of half dimension at every regular point. The signature there, hence every jump, is zero. Litherland's satellite formula \cite[Theorem~2, p.~75]{Li79} applies at roots of unity. Approaching from either side through this dense set suffices because the signatures have one-sided limits. Since $a>0$, the power map preserves the sides, giving
\begin{equation}\label{eq:jump}
  j_{C_{a,b}(K)}(\lambda)=j_{T_{a,b}}(\lambda)+j_K(\lambda^a)\qquad\text{for all }\lambda\in S^1.
\end{equation}
For coprime integers $2\le a<b$, Litherland's torus-knot formula \cite[Proposition~1, pp.~73--74]{Li79} shows that $j_{T_{a,b}}(\lambda)$ is nonzero precisely at the points $\lambda=e(k/ab)$ with $0<k<ab$, $a\nmid k$, and $b\nmid k$; at these points $j_{T_{a,b}}(e(k/ab))\in\{1,-1\}$, taking one constant value $\varepsilon_0\in\{1,-1\}$ whenever $k$ lies in $\{ib+ja:i,j\in\Z_{\ge 1}\}$ and $-\varepsilon_0$ otherwise.

We also use Seifert's cabling formula for the symmetrized Alexander polynomial \cite[Theorem~II, p.~25]{Se50},
\begin{equation}\label{eq:seifert-cable}
  \Delta_{C_{a,b}(K)}(t)=\Delta_{T_{a,b}}(t)\,\Delta_K(t^a),
\end{equation}
and the following algebraic version of the Fox--Milnor condition for slice knots \cite[Theorem~2, p.~262]{FM66}. If $J$ is algebraically slice, then $\Delta_J(t)=\pm t^n f(t)f(t^{-1})$ for some $f\in\Z[t]$ and $n\in\Z$. Indeed, in a basis beginning with a saturated metabolizer, the top left $g\times g$ block of $V$ vanishes. If the off-diagonal blocks are $B,C$, expanding $\det(tV-V^{\mathsf T})$ gives the norm, up to a unit, of $f(t)=\det(tB-C^{\mathsf T})$. In particular, for an algebraically slice knot $J$, every root of $\Delta_J$ on $S^1$ has even multiplicity (as $\bar\lambda=\lambda^{-1}$ and $f$ has real coefficients) and the determinant $|\Delta_J(-1)|=f(-1)^2$ is an integer square.

The next lemma adapts Litherland's highest-order jump argument \cite[pp.~74--75 and Theorem~3, p.~79]{Li79} from torus knots to arbitrary algebraic knots.

\begin{lemma}\label{lem:jump}
Every nontrivial algebraic knot has a nonzero jump on $S^1$, and an algebraic knot is uniquely determined up to oriented ambient isotopy by its jump function.
\end{lemma}

\begin{proof}
By the plane curve cabling criterion in the conventions of \cite[p.~1182]{HKL12} and \cite[Section~1.1, p.~766]{CKP23}, every algebraic knot has an iterated cable description $K_s$ ($s\ge 0$) with $K_0=U$ and $K_i=C_{a_i,b_i}(K_{i-1})$ ($1\le i\le s$), where $a_i,b_i\ge 2$ are coprime integers satisfying $a_1<b_1$ and $b_{i+1}>a_ib_ia_{i+1}$ for $1\le i\le s-1$. To normalize a positive presentation, delete winding-one steps (which preserve the knot) and initial unknotted torus steps, and interchange the first two torus parameters if needed. Deletion preserves the strict growth bound and interchanging preserves their product. For $1\le i<s$ we have $b_{i+1}>a_ib_ia_{i+1}\ge 6a_{i+1}>a_{i+1}$, so $2\le a_i<b_i$ holds for every $1\le i\le s$. Moreover, each companion $K_{i-1}$ is fibered (inductively from $U$ by the exterior fibration of Section~\ref{sec:model}).

Suppose $s\ge 1$ and write $(a,b)=(a_s,b_s)$. We claim by induction on $s$ that \emph{every point of $S^1$ at which $K_s$ has a nonzero jump is a root of unity of order at most $ab$, and at every primitive $ab$-th root of unity $\lambda$ one has $j_{K_s}(\lambda)=j_{T_{a,b}}(\lambda)\in\{1,-1\}$.} For $s=1$ we have $K_1=T_{a,b}$, where both assertions hold directly because $ab\ge 6$ and primitive $ab$-th roots of unity are neither $a$-th nor $b$-th roots of unity. For $s\ge 2$, suppose $j_{K_{s-1}}(\lambda^a)\ne 0$. By the induction hypothesis, $\lambda^a$ is a root of unity of order $d\le a_{s-1}b_{s-1}$, so $\lambda$ is a root of unity of order dividing $ad\le a\,a_{s-1}b_{s-1}<b<ab$. Conversely, if $\lambda$ is a primitive $ab$-th root of unity, then $\lambda^a$ has exact order $b>a_{s-1}b_{s-1}$, so $j_{K_{s-1}}(\lambda^a)=0$; equation~\eqref{eq:jump} then gives $j_{K_s}(\lambda)=j_{T_{a,b}}(\lambda)=\pm 1$. This proves the claim, and evaluating at $\lambda=e(1/ab)$ shows that every nontrivial algebraic knot has a nonzero jump.

To see that $j_{K_s}$ determines $K_s$, note first that $j_{K_s}\equiv 0$ if and only if $s=0$. When $s\ge 1$, the claim identifies $p=ab$ as the maximum order of a root of unity at which $j_{K_s}$ is nonzero, and shows that $j_{K_s}$ agrees with $j_{T_{a,b}}$ on all primitive $p$-th roots of unity. Because $2\le a<b$, we have $(a-1)(b-1)\ge 2$, so $a+b<ab$, and $\gcd(a,b)=1$ implies $\gcd(a+b,ab)=1$. At $k=1$, $1<a+b$ and $1$ cannot be written as $ib+ja$ with $i,j\ge 1$, so $j_{K_s}(e(1/ab))=-\varepsilon_0$. On the other hand, every integer of the form $ib+ja$ with $i,j\ge 1$ satisfies $ib+ja\ge a+b$, and $k=a+b$ itself has this form with $i=j=1$. Consequently, $a+b$ is the smallest integer $k\in\{1,\dots,p-1\}$ coprime to $p$ for which $j_{K_s}(e(k/p))=-j_{K_s}(e(1/p))$. From $ab$ and $a+b$, the ordered pair $(a,b)$ with $a<b$ is uniquely determined. Since $\lambda\mapsto\lambda^a$ maps $S^1$ onto $S^1$, equation~\eqref{eq:jump} uniquely determines $j_{K_{s-1}}$ on $S^1$, and induction on $s$ recovers the entire sequence $(a_1,b_1),\dots,(a_s,b_s)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:algebraic}]
Suppose a nontrivial integral linear combination of pairwise distinct nontrivial algebraic knots bounds a locally flat disk in an integral homology ball. Write the combination as a connected sum of copies of these algebraic knots and of their inverses so that no knot appears together with its inverse. Every nontrivial algebraic knot is a cable $C_{a,b}(K')$ of a fibered algebraic companion $K'$ (possibly $U$) with $2\le a<b$, so $ab\ge 6$, and by~\eqref{eq:mirror} its inverse $C_{a,-b}(-K')$ is a cable of the fibered knot $-K'$ with product $-ab\le -6$. Apply Theorem~\ref{thm:main}. No block can be a singleton, because neither an algebraic knot nor its inverse is algebraically slice by Lemma~\ref{lem:jump}. Every two-element block $\{i,j\}$ has $|a_ib_i|,|a_jb_j|\ge 6$, so $a_ib_i=-a_jb_j$; thus the block consists of an algebraic knot $J$ and the inverse $-J'$ of an algebraic knot $J'$. Since $J\cs -J'$ is algebraically slice, $j_J-j_{J'}=j_{J\cs -J'}\equiv 0$, so $J$ and $J'$ have the same jump function. Lemma~\ref{lem:jump} forces $J=J'$, contradicting the exclusion of opposite copies of the same knot.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rational}]
For every odd integer $c\ge 3$, Seifert's formula~\eqref{eq:seifert-cable} gives $\Delta_{C_{c,1}(K)}(t)=\Delta_{T_{c,1}}(t)\,\Delta_K(t^c)=\Delta_K(t^c)$, so the determinant of $C_{c,1}(K)$ (and of $-C_{c,1}(K)=C_{c,-1}(-K)$) is $|\Delta_K((-1)^c)|=|\Delta_K(-1)|$. Since $|\Delta_K(-1)|$ is not a square, it exceeds $1$, so each $C_{c,1}(K)$ is nontrivial and neither $C_{c,1}(K)$ nor $-C_{c,1}(K)$ is algebraically slice by the Fox--Milnor condition. Suppose a nontrivial integral linear combination of the knots $C_{c,1}(K)$ ($c\ge 3$ odd) bounds a locally flat disk in an integral homology ball, written as a connected sum of copies of $C_{c,1}(K)$ (cabling product $+c$) and $-C_{c,1}(K)=C_{c,-1}(-K)$ (cabling product $-c$) so that for each $c$ only one sign occurs. In Theorem~\ref{thm:main}, singleton blocks are excluded because no summand is algebraically slice, and since $|c|\ge 3\ne 2$, any two-element block must have opposite products $+c$ and $-c$ for the same odd integer $c$, which was excluded.

Now let $K=4_1$. It is fibered of genus $1$ with $\Delta_{4_1}(t)=3-t-t^{-1}$ and nonsquare determinant $|\Delta_{4_1}(-1)|=5$. By Kawauchi's construction \cite[Corollary~2.4 and construction in Section~4]{Ka09} (see also \cite[Lemma~2.1 and Remark~2.2]{ASL23}), $4_1$ bounds a locally flat disk $D\subset B$ in a rational homology ball $B$. By the normal bundle theorem \cite[Theorems~5.14 and~5.16]{FNOP25}, $D$ admits a closed normal disk bundle $\nu(D)\cong D^2\times D^2_2$ meeting $\partial B=S^3$ in a tubular neighborhood $\nu(4_1)\cong S^1\times D^2_2$ (using radius $2$ on the fiber disk). Fix $r_0\in(0,2)$ and let $D'=D^2\times\{r_0\}$. Any Seifert surface $\Sigma_0\subset S^3$ for $4_1$ forms with $-D$ a $2$-cycle in $B$; because $H_2(B;\Q)=0$, its rational intersection number in $B$ with the disjoint proper disk $D'$ vanishes, which means $\operatorname{lk}_{S^3}(4_1,\partial D')=0$, so $\nu(D)\cap S^3$ is zero-framed. For every $c\ge 3$, the subset
\[
  D_c=\{(z^c,r_0 z):z\in\C,\;|z|\le 1\}\subset D^2\times D^2_2=\nu(D)\subset B
\]
is the graph of $w\mapsto (w/r_0)^c$ over $\{|w|\le r_0\}$, hence a properly embedded locally flat disk in $B$ whose boundary in $S^3$ is $C_{c,1}(4_1)$ (up to radial rescaling of $r_0$ to $1$ inside the tube). Deleting an open four-ball in $\operatorname{int}(B)$ centered at an interior point of $D_c$ turns $(B,D_c)$ into a locally flat rational homology concordance from $U$ to $C_{c,1}(4_1)$, so $[C_{c,1}(4_1)]\in\ker\psi_{\mathrm{top}}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cables}]
By~\eqref{eq:mirror}, $-P(K,J,a,q_1,q_2)=P(K,J,a,q_2,q_1)$, and if $k\,P(K,J,a,q_1,q_2)$ bounds a locally flat disk in an integral homology ball $B$, then $k\,P(K,J,a,q_2,q_1)$ bounds one in $-B$. Since $a\ge 2$, $\gcd(a,q_r)=1$ forces $|q_r|\ge 1$, and $\{q_1,q_2\}\ne\{1,-1\}$ when $a=2$ implies that $\max(a|q_1|,a|q_2|)\ge 3$. Passing to the inverse if necessary, we may assume $a|q_1|\ge 3$.

Suppose that $k\ge 1$ copies of $P(K,J,a,q_1,q_2)$ bound a locally flat disk in an integral homology ball. Omit any summands equal to the unknot $U$ (which can occur only for $T_{a,\pm 1}$ when $K=U$ or $J=U$) and apply Theorem~\ref{thm:main} to the remaining nontrivial summands. Let $\omega\in S^1$ be a root of $\Delta_K(s)\Delta_J(s)$ of odd multiplicity, and choose $\lambda\in S^1$ with $\lambda^a=\omega$. By~\eqref{eq:seifert-cable} and invariance of the symmetrized Alexander polynomial under knot inversion,
\[
  \Delta_{C_{a,q_1}(K)}(t)=\Delta_{T_{a,q_1}}(t)\,\Delta_K(t^a),\qquad
  \Delta_{-C_{a,q_1}(J)}(t)=\Delta_{T_{a,q_1}}(t)\,\Delta_J(t^a).
\]
Because $t\mapsto t^a$ has nonzero derivative $a\lambda^{a-1}$ at $\lambda$, the multiplicity of $\Delta_K(t^a)\Delta_J(t^a)$ at $\lambda$ equals the odd multiplicity of $\Delta_K(s)\Delta_J(s)$ at $\omega$, while $(\Delta_{T_{a,q_1}}(t))^2$ has even multiplicity at $\lambda$. Hence the product $\Delta_{C_{a,q_1}(K)}(t)\Delta_{-C_{a,q_1}(J)}(t)$ has odd multiplicity at $\lambda$, so one of the two factors has odd multiplicity at $\lambda$ and the other, call it $f(t)$, has even multiplicity at $\lambda$. Let $Z$ be one of the $k$ copies of the summand ($C_{a,q_1}(K)$ or $-C_{a,q_1}(J)$) whose polynomial has odd multiplicity at $\lambda$. Since $\Delta_Z(\lambda)=0$, we have $\Delta_Z(t)\ne 1$, so $Z\ne U$ was not omitted. By the Fox--Milnor condition, $Z$ is not algebraically slice, so in Theorem~\ref{thm:main} it belongs to a two-element block $\{Z,Z'\}$. Since $|a q_1|\ge 3$, the cabling products of $Z$ and $Z'$ must be opposite. The four summand types in~\eqref{eq:P-knot} have cabling products $aq_1$, $-aq_2$, $aq_2$, and $-aq_1$, with $q_1\ne q_2$:
\begin{itemize}
\item if $Z$ is a copy of $C_{a,q_1}(K)$ (product $aq_1$), then $Z'$ is a copy of $-C_{a,q_1}(J)$ (product $-aq_1$), or of $C_{a,q_2}(J)$ when $q_2=-q_1$;
\item if $Z$ is a copy of $-C_{a,q_1}(J)$ (product $-aq_1$), then $Z'$ is a copy of $C_{a,q_1}(K)$ (product $aq_1$), or of $-C_{a,q_2}(K)$ when $q_2=-q_1$.
\end{itemize}
Because $T_{a,-q_1}=-T_{a,q_1}$ implies $\Delta_{T_{a,-q_1}}(t)=\Delta_{T_{a,q_1}}(t)$, in every case $\Delta_{Z'}(t)=f(t)$, which has even multiplicity at $\lambda$. Thus $\Delta_{Z\cs Z'}(t)=\Delta_Z(t)f(t)$ has odd multiplicity at $\lambda$, contradicting that $Z\cs Z'$ is algebraically slice.

Finally, let $K$ be a nontrivial L-space knot. By Ni \cite[Corollary~1.3 and its proof]{Ni07} (see also \cite{Ni09}), $K$ is fibered and admits integral L-space surgery. By Ozsv\'ath and Szab\'o \cite[Theorem~1.2 and Corollary~1.3]{OS05}, its symmetrized Alexander polynomial has the form
\[
  \Delta_K(t)=\sum_{k=-s}^s (-1)^{s-k} t^{n_k}
\]
with integers $n_{-s}<\dots<n_0=0<\dots<n_s$ satisfying $n_{-k}=-n_k$ and $n_s=g(K)\ge 1$ by fiberedness (the Alexander polynomial of a fibered knot is the characteristic polynomial of its return on first homology up to a unit, by the infinite cyclic cover). Thus $s\ge 1$. Put $f(x)=\Delta_K(e^{ix})$ for $x\in\R$. Symmetry of the exponents makes $f(x)$ real-valued, with mean $\frac{1}{2\pi}\int_0^{2\pi}f(x)\,dx=(-1)^s$ and top Fourier mode $\frac{1}{2\pi}\int_0^{2\pi}f(x)e^{-in_s x}\,dx=1$. If $f(x)$ did not change sign on $[0,2\pi]$, then $|f(x)|=(-1)^s f(x)$ everywhere; because $f$ vanishes at only finitely many points in $[0,2\pi]$ and $e^{-in_s x}$ ($n_s\ge 1$) is nonconstant on $\{f\ne 0\}$, the integral triangle inequality would be strict:
\[
  1=\Big|\frac{1}{2\pi}\int_0^{2\pi}f(x)e^{-in_s x}\,dx\Big|
   <\frac{1}{2\pi}\int_0^{2\pi}|f(x)|\,dx
   =\Big|\frac{1}{2\pi}\int_0^{2\pi}f(x)\,dx\Big|=1,
\]
a contradiction. Thus $f$ changes sign on $\R/2\pi\Z$, and any point where $f$ changes sign gives a root of $\Delta_K$ on $S^1$ of odd multiplicity. Taking $J=U$, $a=2$, $q_1=q$ ($|q|\ge 3$ odd), and $q_2=-1$ gives $P(K,U,2,q,-1)=C_{2,q}(K)\cs -C_{2,-1}(K)\cs -T_{2,q}$, proving the last statement.
\end{proof}

\section{Exteriors of disks}\label{sec:disk}

Let $B$ be an integral homology ball, $D\subset B$ a properly embedded locally flat disk with boundary $\partial D=J\subset S^3$, and $\nu(D)\cong D\times D^2$ a closed normal disk bundle of $D$ \cite[Theorem~5.14]{FNOP25}. Let $X=B\setminus\operatorname{int}(\nu(D))$ be the disk exterior. As checked in the proof of Corollary~\ref{cor:rational}, $H_2(B;\Z)=0$ forces the tube framing on $\partial D$ to be the zero framing, so $\partial X=M_J$ is the oriented zero-framed surgery on $J$. As a compact topological four-manifold, $X$ has the homotopy type of a finite CW complex \cite[Theorem~3.16]{FNOP25}. Applying the Mayer--Vietoris sequence to $B=X\cup_{D\times S^1}(D\times D^2)$ with $\wt H_*(B;\Z)=0$ shows that $X$ is connected, $H_i(X;\Z)=0$ for all $i\ge 2$, and the inclusion of a meridian $\mu\colon S^1\to\partial X\hookrightarrow X$ induces an isomorphism $H_*(S^1;\Z)\xrightarrow{\sim} H_*(X;\Z)$.

Let $X_\infty\to X$ and $M_\infty\to M_J$ be the connected infinite cyclic covers determined by $H_1(X;\Z)\xrightarrow{\sim}\Z$ ($[\mu]\mapsto 1$), let $t\colon X_\infty\to X_\infty$ be the deck transformation corresponding to $+1\in\Z$, and put $X_r=X_\infty/t^r$ for $r\ge 1$. Let $F$ be a field.

\begin{lemma}\label{lem:finite}
\begin{enumerate}
\item[\textup{(a)}] $H_*(X_\infty;F)$ is finite-dimensional over $F$, and $t-1$ is bijective on $H_i(X_\infty;F)$ for every $i\ge 1$.
\item[\textup{(b)}] If $\operatorname{char}(F)=\ell>0$ and $r=\ell^a$ ($a\ge 0$), then $H_*(X_r;F)\cong H_*(S^1;F)$ and $H^2(X_r;F)=0$.
\item[\textup{(c)}] Let $G$ be a finite $\ell$-group ($\ell$ prime) and $W\to X_\infty$ a connected regular $G$-cover such that some lift $\hat t\colon W\to W$ of $t^r$ ($r\ge 1$) normalizes $G$. Then $H_*(W;\F_\ell)$ and $H_*(W;\Q)$ are finite-dimensional.
\end{enumerate}
\end{lemma}

\begin{proof}
Use a finite CW model for $X$ and pull its cyclic covers back along a homotopy equivalence to $X$. The induced maps of covers are equivariant homotopy equivalences. We denote the cellular chain complex upstairs by $C_*(X_\infty)$, a bounded complex of finite free $\Z[t^{\pm1}]$-modules.

(a) Over the principal ideal domain $F[t^{\pm 1}]$, each $H_i(X_\infty;F)$ is finitely generated. From the short exact sequence $0\to C_*(X_\infty;F)\xrightarrow{t-1}C_*(X_\infty;F)\to C_*(X;F)\to 0$, connectedness of $X_\infty$ implies that $t-1=0$ on $H_0(X_\infty;F)\cong F$, so the connecting map $H_1(X;F)\to H_0(X_\infty;F)$ is a surjection between one-dimensional spaces and hence bijective. Since $H_i(X;F)=0$ for all $i\ge 2$, the long exact sequence shows that $t-1$ is bijective on $H_i(X_\infty;F)$ for every $i\ge 1$. Because multiplication by $t-1$ is never surjective on a nonzero free $F[t^{\pm 1}]$-module, $H_i(X_\infty;F)$ is a finitely generated torsion $F[t^{\pm 1}]$-module, hence finite-dimensional over $F$.

(b) In $F[t^{\pm 1}]$ we have $t^r-1=(t-1)^r$, which by (a) is bijective on $H_i(X_\infty;F)$ for all $i\ge 1$ and zero on $H_0(X_\infty;F)\cong F$. The long exact sequence of $0\to C_*(X_\infty;F)\xrightarrow{t^r-1}C_*(X_\infty;F)\to C_*(X_r;F)\to 0$ yields $H_*(X_r;F)\cong H_*(S^1;F)$, and universal coefficients over the field $F$ give $H^2(X_r;F)\cong\Hom_F(H_2(X_r;F),F)=0$.

(c) Since $t$ acts freely with infinite order on $X_\infty$ and $G$ acts freely on $W$, the group $\wh G=\langle G,\hat t\rangle\cong G\rtimes\Z$ acts freely as deck group of $W\to X_r$, so $W/\hat t$ is a $|G|$-sheeted cover of $X_r$. The finite $\ell$-group $G$ acting on any nonzero finite $\F_\ell$-space fixes a nonzero vector, since the number of fixed vectors is divisible by $\ell$ and includes the zero vector. Inducting on the dimension by quotienting by a fixed line gives a filtration of $\F_\ell[G]$ with trivial one-dimensional subquotients. Identifying $H_*(W;\F_\ell)\cong H_*(X_\infty;\F_\ell[G])$, the long exact sequences of this filtration and part (a) show that $\dim_{\F_\ell}H_*(W;\F_\ell)<\infty$. Using a finite CW model for the compact manifold $W/\hat t$ and pulling back its infinite cyclic cover realizes the homology of $W$ via a finite free $\Z[\hat t^{\pm 1}]$-chain complex $C_*$. Finite-dimensionality of $H_*(W;\F_\ell)$ means $C_*\otimes_{\Z[\hat t^{\pm 1}]}\F_\ell(\hat t)$ is acyclic. Every nonzero minor of the boundary matrices of $C_*$ over $\F_\ell[\hat t^{\pm 1}]$ lifts to a nonzero minor over $\Z[\hat t^{\pm 1}]\subset\Q(\hat t)$, so each boundary matrix rank over $\Q(\hat t)$ is at least its rank over $\F_\ell(\hat t)$; because consecutive ranks cannot sum to more than the intermediate chain rank, equality holds throughout and $C_*\otimes_{\Z[\hat t^{\pm 1}]}\Q(\hat t)$ is acyclic. Thus $H_*(W;\Q)$ is a finitely generated torsion $\Q[\hat t^{\pm 1}]$-module, hence finite-dimensional over $\Q$.
\end{proof}

\begin{lemma}\label{lem:lagrange}
Let $V\to\overline V$ be a connected infinite cyclic cover of a compact oriented four-manifold $\overline V$. Write $N=\partial V$ and assume $H_*(V;F)$ is finite-dimensional over $F$. Suppose that $N=Y\times\R$ for a closed oriented surface $Y$ (possibly disconnected), with $\partial V$ carrying the product orientation of $Y\times\R$, and that the generator of the infinite cyclic deck group acts on $N$ by $(y,u)\mapsto(\tau(y),u+1)$. Then the subspace
\[
  P=\im\big(H^1(V;F)\to H^1(Y;F)\big)
\]
is its own annihilator $P=P^\perp$ with respect to the cup product form $\omega_Y(u,v)=\langle u\cup v,[Y]\rangle$ on $H^1(Y;F)$. Moreover, if $\gamma\colon V\to V$ is an orientation-preserving homeomorphism restricting on $N=Y\times\R$ to $(y,u)\mapsto(\gamma_Y(y),u+c)$ for some $c\in\R$, then $\gamma_Y\colon Y\to Y$ is orientation-preserving and $\gamma_Y^*$ is an isometry of $(H^1(Y;F),\omega_Y)$ satisfying $\gamma_Y^*(P)=P$.
\end{lemma}

\begin{proof}
Lift a classifying map $\overline V\to\R/\Z$ to an equivariant $f_0\colon V\to\R$. The difference $u-f_0(y,u)$ on $N$ descends to $\partial\overline V$, so it extends to a continuous real function downstairs by a collar and a cutoff. Add its pullback to $f_0$ to obtain $f$ with $f(y,u)=u$ on all of $N$. Equivariance and compactness of the quotient make $f$ proper, since a compact set whose translates cover $V$ has bounded image. Under Poincar\'e--Lefschetz duality $H^1_c(V;F)\cong H_3(V,N;F)$ and $H^1_c(N;F)\cong H_2(N;F)$, the compactly supported class $(f|_N)^*[\R]\in H^1_c(Y\times\R;F)$ is dual to the fundamental class $[Y\times\{0\}]\in H_2(N;F)$ (summed over all connected components of $Y$), and naturality of the boundary map $H_3(V,N;F)\to H_2(N;F)$ shows that $[Y\times\{0\}]$ bounds in $H_*(V;F)$. Hence $\omega_Y(u,v)=\langle \tilde u\cup\tilde v,i_*[Y\times\{0\}]\rangle=0$ for all $u=i^*\tilde u,v=i^*\tilde v\in P$, giving $P\subseteq P^\perp$.

Put $R=F[\hat t^{\pm 1}]$, where $\hat t$ generates the deck group of $V\to\overline V$. Since $H_*(V;F)$ and $H_*(N;F)\cong H_*(Y;F)$ are finite-dimensional over $F$, all three graded $R$-modules $H_*(\overline V;R)=H_*(V;F)$, $H_*(\partial\overline V;R)=H_*(N;F)$, and $H_*(\overline V,\partial\overline V;R)=H_*(V,N;F)$ are finitely generated torsion modules over the principal ideal domain $R$. Write $i_*$ for the inclusion on first homology. Here is the rank calculation in the spirit of Milnor's duality \cite[Assertion~9, p.~127]{Mi68}. We use twisted Poincar\'e--Lefschetz duality for topological manifolds \cite[Theorem~A.15 and Lemmas~A.13 and~A.24]{FNOP25} to avoid any triangulation assumption. It identifies the boundary map $H_2(V,N;F)\to H_1(N;F)$ with restriction in degree two over $R$, up to sign and the involution $\hat t\mapsto\hat t^{-1}$. By the natural universal coefficient sequence the latter map is $\operatorname{Ext}^1_R(i_*,R)$ for $i_*\colon H_1(N;F)\to H_1(V;F)$, since the Hom terms vanish on torsion. On finitely generated torsion modules this contravariant functor is exact and preserves $F$-dimension. Indeed $R$ has global dimension one and $\operatorname{Ext}^1_R(R/(d),R)\cong R/(d)$ for $d\ne0$. Factoring $i_*$ through its image shows that the two maps have equal ranks. Consequently $\dim_F\ker i_*=\dim_F\im\partial_*=\rk i_*=\dim_F P$, so $\dim_F H^1(Y;F)=\dim_F H_1(N;F)=\dim_F\ker i_*+\rk i_*=2\dim_F P$. Because $\omega_Y$ is nondegenerate on $H^1(Y;F)$, we conclude $P=P^\perp$.

Finally, if $\gamma\colon V\to V$ is orientation-preserving and restricts on $\partial V=Y\times\R$ to $\gamma_N(y,u)=(\gamma_Y(y),u+c)$, then $\gamma_N$ preserves the boundary orientation of $Y\times\R$ and $u\mapsto u+c$ preserves the orientation of $\R$, so $\gamma_Y$ preserves the orientation class $[Y]$ and $\gamma_Y^*$ preserves $\omega_Y$. With $\iota_0(y)=(y,0)$, the maps $\gamma_N\circ\iota_0$ and $\iota_0\circ\gamma_Y$ are homotopic in $Y\times\R$ via $(y,s)\mapsto(\gamma_Y(y),sc)$ ($s\in[0,1]$), so $\gamma_Y^*(\iota_0^* i_N^*\alpha)=\iota_0^* i_N^*(\gamma^*\alpha)\in P$ for every $\alpha\in H^1(V;F)$, and applying the same argument to $\gamma^{-1}$ gives $\gamma_Y^*(P)=P$.
\end{proof}

\section{The zero surgery on a sum of cables}\label{sec:model}

Let $J=\cs_{i\in I}J_i$ with $J_i=C_{a_i,b_i}(K_i)$ as in Theorem~\ref{thm:main}, and set $n_i=a_ib_i$. The empty family has the empty partition, so assume $I\ne\emptyset$. Since $a_i\ge 2$, $\gcd(a_i,b_i)=1$, and $J_i$ is nontrivial (so $|b_i|\ge 2$ whenever $K_i=U$), we have $|n_i|\ge 2$ for every $i\in I$. For $z\in\C^\times$, denote by $\ang z\in\R/\Z$ its argument measured in full turns, so $z=|z|\,e(\ang z)$.

\begin{definition}\label{def:cable-space}
Fix coprime integers $a\ge 2$ and $b$, and choose a smooth cutoff function $\chi\colon[0,2]\to[0,1]$ equal to $1$ on $[0,\frac{3}{2}]$ and to $0$ on $[\frac{7}{4},2]$. On the solid torus $V=S^1\times\{w\in\C:|w|\le 2\}$ with coordinates $(\zeta,w)$ and product orientation, define $p\colon V\to\C$ and the smooth circle flow $R_u\colon V\to V$ ($u\in\R$) by
\[
  p(\zeta,w)=w^a-\chi(|w|)\,\zeta^b,\qquad R_u(\zeta,w)=\big(e(au)\zeta,\,e(bu)w\big).
\]
\end{definition}

Because $|e(bu)w|=|w|$, the identity $p\circ R_u=e(abu)\,p$ holds identically on all of $V$. If $p(\zeta,w)=0$, then $|w|^a=\chi(|w|)\le 1$, which cannot occur on $(\frac{3}{2},2]$ (where $|w|^a\ge(\frac{3}{2})^2>1$); on $[0,\frac{3}{2}]$ we have $\chi(|w|)=1$, so $|w|=1$ and $w^a=\zeta^b$. Thus $p^{-1}(0)=\{(\xi^a,\xi^b):\xi\in S^1\}$ is precisely the $(a,b)$-cable of the core. Choosing integers $r_0,s_0$ with $ar_0+bs_0=1$ and setting $z=\zeta^{r_0}(w/|w|)^{s_0}\in S^1$ near $p^{-1}(0)$, we obtain $z(\xi^a,\xi^b)=\xi$, $z\circ R_u=e(u)\,z$, and $\frac{\partial p}{\partial w}=aw^{a-1}\ne 0$ along $p^{-1}(0)$. The derivative on a normal $w$-plane preserves orientation, and the cable parameter has positive longitudinal derivative $a$. For sufficiently small $\varepsilon\in(0,\frac{1}{2})$, the pair $(z,p)$ therefore gives an orientation-preserving coordinate diffeomorphism from an $R_u$-invariant open neighborhood of $p^{-1}(0)$ onto $S^1\times\{|p|<\varepsilon\}$ in which $R_u(z,p)=(e(u)z,e(abu)p)$. We define the \emph{cable space} to be the compact oriented three-manifold $N_{a,b}=\{(\zeta,w)\in V:|p(\zeta,w)|\ge\varepsilon\}$. Since $\frac{d}{du}\big|_{u=0}\ang p(R_u(\zeta,w))=ab\ne 0$ everywhere on $N_{a,b}$ and $R_u$ is tangent to both boundary tori $\{|p|=\varepsilon\}$ and $\{|w|=2\}$, the map $\ang p\colon N_{a,b}\to\R/\Z$ is a smooth submersion on $N_{a,b}$ and on $\partial N_{a,b}$.

\subsection*{Assembly and fibration}
To see the connected sum gluing, start with a disk with $|I|$ holes times a meridian circle. Attach each summand exterior to a hole, matching the circle factor to its meridian and the reverse of the induced hole boundary to its preferred longitude. Split the region by arcs with both ends on the outer boundary into $|I|$ annuli with one original hole apiece. Each annulus times the circle just adds a collar to one exterior, and the splitting arcs times the circle are the gluing annuli. The outer planar boundary is the joined longitude, homologous to the sum of the preferred longitudes and hence null-homologous in the exterior. Zero surgery fills it with a disk times the meridian circle. Thus with $\Sigma$ an oriented sphere with $|I|$ open disks removed, $M=M_J$ is the union of the following pieces.
\begin{itemize}
\item $\Sigma\times S^1$, with product orientation and circle coordinate $\theta\in\R/\Z$;
\item for each $i\in I$, an outer collar $c_i=(\R/\Z)_x\times[0,1]_s\times(\R/\Z)_\theta$ from the $i$-th boundary torus of $\Sigma\times S^1$ at $s=0$ (matching $\theta$, and orienting $x$ opposite to the outward boundary orientation of $\Sigma$) to $\{|p|=\varepsilon\}\subset\partial N_i$ ($N_i=N_{a_i,b_i}$) at $s=1$ via $(x,\theta)=(\ang z,\ang p)$;
\item the cable spaces $N_i$;
\item for each $i\in I$, an inner collar $c'_i=(\R/\Z)_x\times[0,1]_s\times(\R/\Z)_\theta$ from $\{|w|=2\}\subset\partial N_i$ at $s=0$ via $(x,\theta)=(\ang\zeta,\ang w)$ to $\partial E_i$ at $s=1$; and
\item the companion exteriors $E_i=S^3\setminus\operatorname{int}(\nu(K_i))$, where $(x,\theta)$ on $\partial E_i$ are the oriented zero-framed longitude and positive meridian of $K_i$.
\end{itemize}
Let $\phi_i\colon E_i\to\R/\Z$ be a smooth fibration of $E_i$ that agrees near $\partial E_i$ with projection onto the meridian coordinate $\theta$ (when $K_i=U$, $E_i\cong D^2\times S^1$ is fibered by meridian disks with $\phi_i=\theta$). Because $\chi(|w|)=0$ near $|w|=2$, we have $p(\zeta,w)=w^{a_i}$ and hence $\ang p=a_i\ang w\bmod 1$ near $\{|w|=2\}$. Therefore the formulas $\theta$ on $\Sigma\times S^1$ and on $c_i$, $\ang p$ on $N_i$, $a_i\theta\bmod 1$ on $c'_i$, and $a_i\phi_i\bmod 1$ on $E_i$ are submersions and agree on product collars (using $|p|$ or $|w|$ as transverse variable). To check the longitude used in the gluing, first work in the summand exterior $N_i\cup c'_i\cup E_i$. Join $(\ang p)^{-1}(0)\cap N_i$ to the $a_i$ pages of $E_i$ at $\phi_i=k/a_i$ by the annuli $\theta=k/a_i$ in $c'_i$, for $0\le k<a_i$. The oriented level surface has just one boundary curve, $\{|p|=\varepsilon,\;\ang p=0\}$. This parallel of $J_i$ is thus its zero-framed longitude. The glued map is a smooth fibration $\phi\colon M\to\R/\Z$ by compactness and has degree $+1$ on the oriented meridian of $J$.

We prescribe a smooth flow $\Phi_u\colon M\to M$ ($u\in\R$) satisfying $\phi\circ\Phi_u=\phi+u\bmod 1$ as follows:
\begin{itemize}
\item on $\Sigma\times S^1$, $\Phi_u(y,\theta)=(y,\theta+u)$;
\item on each outer collar $c_i$, $\Phi_u(x,s,\theta)=(x+u\,g_i(s),s,\theta+u)$, where $g_i\colon[0,1]\to\R$ is smooth, equal to $0$ near $s=0$, and equal to $1/n_i$ near $s=1$;
\item on each cable space $N_i$, $\Phi_u=R_{u/n_i}$, which matches $(x+u/n_i,\theta+u)$ at $\{|p|=\varepsilon\}$ and acts near $\{|w|=2\}$ by $(\ang\zeta,\ang w)\mapsto(\ang\zeta+u/b_i,\ang w+u/a_i)$;
\item on each inner collar $c'_i$, $\Phi_u(x,s,\theta)=(x+u\,h_i(s),s,\theta+u/a_i)$, where $h_i\colon[0,1]\to\R$ is smooth, equal to $1/b_i$ near $s=0$, and equal to $0$ near $s=1$;
\item on each companion exterior $E_i$, $\Phi_u$ integrates a smooth vector field lifting the constant field $\frac{1}{a_i}\frac{\partial}{\partial\theta}$ along $\phi_i$ and equal to the product vector field $(0,\frac{1}{a_i}\frac{\partial}{\partial\theta})$ on a boundary collar of $\partial E_i$.
\end{itemize}
Orient the closed fiber $\wh F=\phi^{-1}(0)$ by the convention $\omega_M=\omega_{\wh F}\wedge d\phi$. Near the cable the ambient orientation is $dx\wedge d|p|\wedge d\theta$, with $s$ increasing into the exterior. Thus the fiber orientation on $c_i\cap\wh F$ is $dx\wedge ds$. At $s=0$, $\partial_s$ points out of $\Sigma$, giving boundary orientation $-dx$ there. At the inner seam $s$ increases with $|w|$, giving the same product convention. Put $\tau=\Phi_{-1}|_{\wh F}$. In the pullback $M_\infty=\{(z,u)\in M\times\R:\phi(z)\equiv u\pmod 1\}$ with $t(z,u)=(z,u+1)$, we have
\begin{equation}\label{eq:cover}
  \Psi\colon\wh F\times\R\xrightarrow{\;\sim\;} M_\infty,\quad (y,u)\longmapsto(\Phi_u(y),u),\qquad
  (\Psi^{-1}\circ t\circ\Psi)(y,u)=(\tau(y),u+1).
\end{equation}

\subsection*{Pieces of the closed fiber}
The closed fiber $\wh F$ decomposes along smooth boundary circles into five families of subsurfaces:
\begin{enumerate}
\item The punctured sphere $\Sigma$, on which $\tau|_{\Sigma}=\id_{\Sigma}$.
\item In each outer collar $c_i$, the annulus $c_i\cap\wh F=(\R/\Z)_x\times[0,1]_s$, on which $\tau^k(x,s)=(x-k\,g_i(s),s)$. Denote its core circle $\{s=\frac{1}{2}\}$, oriented by increasing $x$, by $\partial_i$.
\item In each cable space $N_i$, the fiber $Q_i=N_i\cap\wh F$. Because $N_i$ is connected and $\ang p$ has degree $1$ on the cable meridian, $Q_i$ is a connected compact oriented surface with one outer boundary circle $\{|p|=\varepsilon,\;\ang p=0\}$ and $a_i$ inner boundary circles $\{|w|=2,\;a_i\ang w\equiv 0\pmod 1\}$. On $Q_i$, $\tau|_{Q_i}=R_{-1/n_i}$ has exact finite order $|n_i|$ (already detected at the outer boundary) and, where $w\ne0$, lowers $\ang w$ by $1/a_i$, thereby permuting the $a_i$ inner boundary circles in a single cycle of length $a_i$.
\item In each inner collar $c'_i$, the $a_i$ annuli $(\R/\Z)_x\times[0,1]_s\times\{q/a_i\}$ ($q\in\Z/a_i\Z$), on which $\tau(x,s,q/a_i)=(x-h_i(s),s,(q-1)/a_i)$ preserves the level $s$ and permutes the $a_i$ annuli and their core circles $\partial'_{i,q}=\{s=\frac{1}{2}\}$ in a single cycle.
\item In each companion exterior $E_i$, the $a_i$ copies $\phi_i^{-1}(q/a_i)$ ($q\in\Z/a_i\Z$) of the fiber of $K_i$, permuted in a single cycle by $\tau$. We keep these $a_i$ companion fibers separate from $Q_i$ for every $i\in I$, including when $K_i=U$ and each copy is a disk.
\end{enumerate}

For each $i\in I$, let $F_i\subset\wh F$ be the connected compact subsurface on the far side of $\partial_i$ from $\Sigma$ (so $\partial F_i=\partial_i$, oriented by $+x$), and let $\wh F_i=F_i\cup_{\partial_i}D^2$ be the closed oriented surface obtained by capping $\partial_i$ with a disk. Applying the model above to a single summand $|I|=1$ (where $\Sigma$ is a disk) identifies $\wh F_i$, together with $\tau|_{F_i}$ coned over the cap, with the closed fiber and inverse return map of $M_{J_i}$ up to isotopy. The remaining half-collar and disk together form a disk, and any extension of the same boundary action there is isotopic to the cone relative to the boundary by the Alexander trick. Collapsing the complement $\wh F\setminus\bigsqcup_{i\in I}\operatorname{int}(F_i)\simeq\Sigma$ induces, for every field $F$, an orthogonal $\tau^*$-equivariant decomposition
\[
  H^1(\wh F;F)=\bigoplus_{i\in I}V_i,\qquad V_i=H^1(\wh F_i;F),\qquad \omega_{\wh F}=\bigoplus_{i\in I}\omega_i.
\]

\section{Which curves are linked by the disk}\label{sec:labels}

Assume now that $J=\cs_{i\in I}J_i$ bounds a locally flat disk in an integral homology ball, with exterior $X$ as in Section~\ref{sec:disk}. By Lemma~\ref{lem:lagrange} and~\eqref{eq:cover}, the restriction image $P_F=\im\big(H^1(X_\infty;F)\to H^1(\wh F;F)\big)$ satisfies $P_F^\perp=P_F$ and $\tau^*(P_F)=P_F$ for every field $F$. Let the product algebra $F^I$ act on $\bigoplus_{i\in I}V_i$ diagonally by $(x\cdot u)_i=x_i u_i$, and put $\mathcal{A}_F=\{x\in F^I:x\cdot P_F\subseteq P_F\}$. Because $P_F^\perp=P_F$, we have
\begin{equation}\label{eq:algebra}
  x\in\mathcal{A}_F\iff \sum_{i\in I} x_i\,\omega_i(u_i,v_i)=0\quad\text{for all }u,v\in P_F.
\end{equation}
Clearly $\mathcal{A}_F$ is a unital $F$-subalgebra of $F^I$. For any unital $F$-subalgebra $\mathcal{A}\subseteq F^I$, let $\pi$ be the partition of $I$ into equivalence classes under $i\sim j\iff(\forall x\in\mathcal{A},\;x_i=x_j)$; for any two distinct blocks $\beta\ne\beta'$, picking $x\in\mathcal{A}$ with $x_\beta\ne x_{\beta'}$ gives $y=(x_\beta-x_{\beta'})^{-1}(x-x_{\beta'}\cdot 1)\in\mathcal{A}$ equal to $1$ on $\beta$ and $0$ on $\beta'$, and multiplying these elements over all $\beta'\ne\beta$ shows that the block indicator $1_\beta$ belongs to $\mathcal{A}$. Hence $\mathcal{A}$ consists precisely of the functions in $F^I$ constant on the blocks of $\pi$.

\emph{Let $\pi$ denote the partition associated to $F=\Q$.} Then $P_\Q=\bigoplus_{\beta\in\pi}1_\beta P_\Q$, and each $1_\beta P_\Q$ is a $\tau^*$-invariant self-annihilating subspace of $\bigoplus_{i\in\beta}V_i$. Under Poincar\'e duality, $\bigoplus_{i\in\beta}H^1(\wh F_i;\Q)\cong H_1(S_\beta;\Q)$ for the fiber Seifert surface $S_\beta=\natural_{i\in\beta}S_i\subset S^3$ of the fibered knot $J_\beta=\cs_{i\in\beta}J_i$. Capping does not change first homology. The connected sum fiber has the orthogonal sum of the summand intersection forms, and its return induces their direct sum on homology by the decomposition in Section~\ref{sec:model}. With $T_\beta$ the positive return and $V_\beta(u,v)=\operatorname{lk}(u^+,v)$ the Seifert pairing, flowing the positive push-off through the open pages gives
\[
 V_\beta(u,v)=\operatorname{lk}((T_\beta u)^-,v)=V_\beta(v,T_\beta u).
\]
Thus $V_\beta T_\beta=V_\beta^{\mathsf T}$ and $V_\beta(I-T_\beta)$ is the unimodular intersection pairing up to sign. Both factors are invertible over $\Q$. Invariance under the return or its inverse is equivalent here, including under the duality identification. Hence $I-T_\beta$ maps the $T_\beta$-invariant half-dimensional subspace $L_\Q\subset H_1(S_\beta;\Q)$ dual to $1_\beta P_\Q$ onto itself; writing any $w\in L_\Q$ as $(I-T_\beta)w'$ with $w'\in L_\Q$ yields $u^{\mathsf{T}}V_\beta w=u^{\mathsf{T}}V_\beta(I-T_\beta)w'=0$ for all $u,w\in L_\Q$. Intersecting $L_\Q$ with $H_1(S_\beta;\Z)$ gives a saturated half-rank subgroup, hence a direct summand and a Seifert metabolizer, proving
\begin{equation}\label{eq:blocks}
  \cs_{i\in\beta}J_i\text{ is algebraically slice for every block }\beta\in\pi.
\end{equation}

\begin{lemma}\label{lem:almost}
For all but finitely many primes $\ell$, the partition associated to $F=\F_\ell$ is also $\pi$.
\end{lemma}

\begin{proof}
Since $\Z[t^{\pm 1}]$ is Noetherian and the lifted chain model of Section~\ref{sec:disk} is finite free over this ring, $H=H_1(X_\infty;\Z)$ and its $\Z$-torsion submodule $T_\Z(H)$ are finitely generated $\Z[t^{\pm 1}]$-modules; thus $T_\Z(H)$ is annihilated by a positive integer $M_0$. By Lemma~\ref{lem:finite}(a) for $F=\Q$, $\dim_\Q(H\otimes_\Z\Q)<\infty$, so some nonzero polynomial $f(t)=c_d t^d+\dots+c_0\in\Z[t]$ with $c_0 c_d\ne 0$ satisfies $f(t)H\subseteq T_\Z(H)$. Over $R_1=\Z[1/(M_0 c_0 c_d)]$, $H\otimes_\Z R_1$ is annihilated by $f(t)$ whose leading and constant coefficients are units in $R_1$, hence is finitely generated over the principal ideal domain $R_1$; inverting the elementary divisors of its $R_1$-torsion produces a positive integer $N$ such that $H_1(X_\infty;\Z[1/N])$ is a finitely generated free $R_N$-module ($R_N=\Z[1/N]$).

Because $H_0(X_\infty;R_N)\cong R_N$ is free, universal coefficients identify $H_1(X_\infty;\F_\ell)$ with $H_1(X_\infty;R_N)\otimes_{R_N}\F_\ell$ and hence identify $H^1(X_\infty;\F_\ell)$ with $H^1(X_\infty;R_N)\otimes_{R_N}\F_\ell$ for every prime $\ell\nmid N$. Fix an $R_N$-basis $e_1,\dots,e_m$ of the free module $H^1(X_\infty;R_N)$ and let $\rho\colon H^1(X_\infty;R_N)\to H^1(\wh F;R_N)$ be restriction. By~\eqref{eq:algebra}, over $F=\Q$ and over $F=\F_\ell$ ($\ell\nmid N$), the space $\mathcal{A}_F$ is the kernel of the $m^2\times |I|$ matrix with entries $B_{(a,b),i}=\omega_i(\rho(e_a)_i,\rho(e_b)_i)\in R_N$, viewed over $\Q$ and modulo $\ell$, respectively. Each indicator $1_\beta\in\{0,1\}^I\subset R_N^I$ ($\beta\in\pi$) lies in $\ker B$ over $R_N$, hence its mod-$\ell$ reduction lies in $\mathcal{A}_{\F_\ell}$. For all primes $\ell\nmid N$ not dividing a chosen nonzero minor of size $\rk_\Q(B)$ (the empty determinant is $1$), $\rk_{\F_\ell}(B\bmod\ell)=\rk_\Q(B)$, so $\dim_{\F_\ell}\mathcal{A}_{\F_\ell}=\dim_\Q\mathcal{A}_\Q=|\pi|$, and the $|\pi|$ disjoint-support vectors $\{1_\beta\bmod\ell:\beta\in\pi\}$ form a basis of $\mathcal{A}_{\F_\ell}$.
\end{proof}

From now on, fix an odd prime $\ell$ satisfying Lemma~\ref{lem:almost} with $\ell\nmid\prod_{i\in I}n_i$. Put $A=H_1(X_\infty;\F_\ell)$, a finite-dimensional $\F_\ell$-vector space by Lemma~\ref{lem:finite}(a). Since $J_i$ is nontrivial and fibered, $\wh F_i$ has positive genus $g_i\ge 1$. Use standard based handle loops on each oriented surface with one boundary circle, in a common polygon convention. Reduce their integral homology classes to obtain a symplectic basis $(\alpha_{i,1},\beta_{i,1},\dots,\alpha_{i,g_i},\beta_{i,g_i})$ of $H_1(F_i;\F_\ell)=H_1(\wh F_i;\F_\ell)$ dual to $\omega_i$, and let $\eta_i\in\Lambda^2 A$ be the image of $\sum_{k=1}^{g_i}\alpha_{i,k}\wedge\beta_{i,k}$ under $H_1(F_i;\F_\ell)\to H_1(X_\infty;\F_\ell)=A$. For every $u,v\in A^*=H^1(X_\infty;\F_\ell)$, evaluating $u\wedge v\in(\Lambda^2 A)^*$ on $\eta_i$ gives $\omega_i(u_i,v_i)$. Since $\{u\wedge v:u,v\in A^*\}$ spans $(\Lambda^2 A)^*$, equation~\eqref{eq:algebra} and Lemma~\ref{lem:almost} become
\begin{equation}\label{eq:eta}
  \sum_{i\in I}x_i\eta_i=0\text{ in }\Lambda^2 A\iff x\in\F_\ell^I\text{ is constant on the blocks of }\pi.
\end{equation}

\begin{lemma}\label{lem:partner}
For $i\in I$, one has $\eta_i=0$ if and only if $\{i\}$ is a block of $\pi$. If $\eta_i\ne 0$, $j\in I\setminus\{i\}$, and $\eta_j=c\,\eta_i$ for some $c\in\F_\ell^\times$, then $\{i,j\}$ is a block of $\pi$ and $\eta_j=-\eta_i$.
\end{lemma}

\begin{proof}
Applying~\eqref{eq:eta} to $x=1_{\{i\}}$ gives the first assertion. If $\eta_i\ne 0$ and $\eta_j=c\,\eta_i$ with $c\ne 0$ and $j\ne i$, then $c\,1_{\{i\}}-1_{\{j\}}$ satisfies~\eqref{eq:eta} and is therefore constant on the blocks of $\pi$. By the first assertion, the block $\beta$ containing $i$ has at least two elements. Because $c\,1_{\{i\}}-1_{\{j\}}$ takes value $c\ne 0$ at $i$, value $-1\ne 0$ at $j$, and value $0$ outside $\{i,j\}$, constancy on $\beta$ excludes every element outside $\{i,j\}$ from $\beta$ and forces $\beta=\{i,j\}$ and $c=-1$.
\end{proof}

\section{A finite cover of the infinite cyclic cover}\label{sec:cover}

Let $T=t_*\in\operatorname{GL}(A)$ be the automorphism induced by $t$, write the order of $T$ in the finite group $\operatorname{GL}(A)$ as $r q_T$ where $r=\ell^a$ ($a\ge 0$) and $\ell\nmid q_T$, and put $T'=T^r$, so $(T')^{q_T}=\id_A$. Let $C=\{u\in\Lambda^2 A:(\Lambda^2 T')(u)=u\}$ be the fixed subspace, and let $E=\frac{1}{q_T}\sum_{k=0}^{q_T-1}(\Lambda^2 T')^k\colon\Lambda^2 A\to C$ be the invariant projection. Since $\ell$ is odd, $\frac{1}{2}\in\F_\ell$ is defined, and $G=A\times C$ becomes a group of order $\ell^{\dim A+\dim C}$ under
\[
  (x,u)(y,v)=\big(x+y,\;u+v+\tfrac{1}{2}E(x\wedge y)\big),\qquad (x,u)^{-1}=(-x,-u).
\]
Bilinearity gives associativity. The group $G$ has nilpotence class at most two. Its commutators are $[(x,u),(y,v)]=(0,E(x\wedge y))$, and because $E\circ\Lambda^2 T'=E$, the map $\beta(x,u)=(T'x,u)$ is an automorphism of $G$. Let $\wh G=G\rtimes_\beta\Z$ be the semidirect product in which $+1\in\Z$ acts by $\beta$. Then $\{0\}\times C$ is central in all of $\wh G$. We call the projection $\wh G\to\Z$ the \emph{height}.

\begin{lemma}\label{lem:cover}
There exists a surjective homomorphism $\varrho\colon\pi_1(X_r)\twoheadrightarrow\wh G$ that restricts on $\pi_1(X_\infty)$ to a surjection onto $G$ lifting the Hurewicz projection $\pi_1(X_\infty)\twoheadrightarrow A$, and that preserves heights.
\end{lemma}

\begin{proof}
Fix $* \in\Sigma\subset\wh F$. Since $\tau(*)=*$, the points $\tilde x_0=(*,0)$ and $t^r(\tilde x_0)=(*,r)$ in $\partial X_\infty=\wh F\times\R$ project to the same basepoint $x_0\in X_r$, and the path $s\mapsto(*,sr)$ ($s\in[0,1]$) descends to a height-one loop $\gamma_0\in\pi_1(X_r,x_0)$ whose conjugation action on $\pi_1(X_\infty,\tilde x_0)$ induces $(t^r)_*=T'$ on $A=H_1(X_\infty;\F_\ell)$ (under standard left-to-right path concatenation $\sigma\cdot\sigma'$). Hence $\pi_1(X_r,x_0)$ surjects onto $\wh G/(\{0\}\times C)=A\rtimes_{T'}\Z$.

Because $\{0\}\times C$ is central in $\wh G$, the pullback of $1\to C\to\wh G\to A\rtimes_{T'}\Z\to 1$ along $\pi_1(X_r,x_0)\twoheadrightarrow A\rtimes_{T'}\Z$ is a central extension of $\pi_1(X_r,x_0)$ by the trivial module $C$, classified by a class in $H^2(\pi_1(X_r,x_0);C)$. The classifying map $X_r\to K(\pi_1(X_r,x_0),1)$ induces an injection $H^2(\pi_1(X_r,x_0);C)\hookrightarrow H^2(X_r;C)$ (one may build the target from a CW model of the source by adding cells in dimensions at least three), and $H^2(X_r;C)\cong H^2(X_r;\F_\ell)^{\dim C}=0$ by Lemma~\ref{lem:finite}(b). Thus the surjection lifts to a height-preserving homomorphism $\varrho\colon\pi_1(X_r,x_0)\to\wh G$. Its image $H_0=\varrho(\pi_1(X_\infty,\tilde x_0))\le G$ surjects onto $A$, so $H_0$ contains all group commutators $[(x,u),(y,v)]=(0,E(x\wedge y))$ for $x,y\in A$. Since $E\colon\Lambda^2 A\to C$ is surjective and multiplication on $\{0\}\times C$ is vector addition, these commutators generate $\{0\}\times C$; therefore $H_0=G$, and since $\varrho(\gamma_0)$ has height $1$, $\varrho$ is surjective.
\end{proof}

Let $W\to X_r$ be the connected regular covering space with deck group $\wh G$ corresponding to $\ker\varrho$, where $\varrho([\sigma])\in\wh G$ acts on the left by prepending $\sigma$. Then $W\to X_\infty$ is a connected regular $G$-cover. By~\eqref{eq:cover}, $\partial W$ is identified with $Y\times\R$, where $Y\subset\partial W$ is the preimage of $\wh F\times\{0\}\subset\partial X_\infty$ (a closed oriented surface, possibly disconnected), and any $\gamma\in\wh G$ of height $k$ acts on $\partial W=Y\times\R$ by $(y,u)\mapsto(\gamma_Y(y),u+kr)$, where $\gamma_Y\colon Y\to Y$ covers $\tau^{kr}$. Choosing any lift $\hat t\in\wh G$ of height $1$ and applying Lemmas~\ref{lem:finite}(c) and~\ref{lem:lagrange} to $W\to W/\hat t$ (the latter quotient is compact and finite over $X_r$, the coordinate in Lemma~\ref{lem:lagrange} is $u/r$, and we extend scalars from $\Q$ to $\R$) shows that
\begin{equation}\label{eq:lagrange}
  P_Y=\im\big(H^1(W;\R)\to H^1(Y;\R)\big)\text{ satisfies }P_Y=P_Y^\perp\text{ and }\gamma_Y^*(P_Y)=P_Y\text{ for all }\gamma\in\wh G.
\end{equation}

\begin{lemma}\label{lem:holonomy}
For every $i\in I$, the deck transformation in $G$ determined by the oriented loop $\partial_i$ is $z_i=(0,\kappa\eta_i)\in\{0\}\times C$, where the sign $\kappa\in\{1,-1\}$ is independent of $i$. For every connected component $\tilde c\subset Y$ of the preimage of $\partial_i$, one has $\Stab_G(\tilde c)=\langle z_i\rangle$; consequently $\tilde c\to\partial_i$ is a homeomorphism if $\eta_i=0$ and an $\ell$-fold connected cover if $\eta_i\ne 0$.
\end{lemma}

\begin{proof}
Because $\tau$ preserves $F_i$ and its orientation, $(\tau|_{F_i})_*$ is symplectic on $H_1(\wh F_i;\F_\ell)$ and therefore fixes $\sum_{k=1}^{g_i}\alpha_{i,k}\wedge\beta_{i,k}$. In $M_\infty\cong\wh F\times\R$, $t_*$ agrees with $\tau_*$ on $H_1(\wh F;\F_\ell)$, so $(\Lambda^2 T)(\eta_i)=\eta_i$, whence $\eta_i\in C$ and $E(\eta_i)=\eta_i$. On each compact connected oriented surface $F_i$ of genus $g_i\ge 1$ with single boundary circle $\partial_i$ (carrying the outward boundary orientation $+x$ of $F_i$), $\partial_i$ is freely homotopic in $F_i$ to $\big(\prod_{k=1}^{g_i}[\tilde\alpha_{i,k},\tilde\beta_{i,k}]\big)^\kappa$ for loops representing the symplectic basis, with one universal sign $\kappa\in\{1,-1\}$. Its image under $\varrho$ is therefore $\prod_{k=1}^{g_i}(0,E(\alpha_{i,k}\wedge\beta_{i,k}))^\kappa=(0,\kappa E(\eta_i))=(0,\kappa\eta_i)=z_i$; since $z_i$ is central in $\wh G$, this image does not depend on the choice of base path from $x_0$ to $\partial_i$. Lifting one positive turn around $\partial_i$ from any point $\tilde p\in\tilde c$ moves $\tilde p$ to $z_i(\tilde p)$, which lies on the same component. Conversely, if $v\in G$ preserves $\tilde c$, join $\tilde p$ to $v(\tilde p)$ inside $\tilde c$. Its projection is a loop of some degree $d$ around $\partial_i$, so $v(\tilde p)=z_i^d(\tilde p)$. Freeness on the fiber implies $v=z_i^d$. Thus $\Stab_G(\tilde c)=\langle z_i\rangle$, which is trivial when $\eta_i=0$ and cyclic of order $\ell$ when $\eta_i\ne 0$.
\end{proof}

\section{The signature of an isometry}\label{sec:signature}

\begin{definition}\label{def:sigma}
Let $(H,\omega)$ be a finite-dimensional real vector space equipped with a nondegenerate alternating bilinear form $\omega$, and let $g\colon H\to H$ be an isometry of $\omega$. Extend $\omega$ $\C$-bilinearly to $H_\C=H\otimes_\R\C$, equip $H_\C$ with the nondegenerate Hermitian form $h(u,v)=i\,\omega(u,\bar v)$, and for $\lambda\in\C$ let $H_\lambda=\ker((g-\lambda I)^{\dim H})\subseteq H_\C$ be the generalized eigenspace. Because $g$ preserves $h$, induction on nilpotency degree shows that $H_\lambda$ and $H_\nu$ are $h$-orthogonal whenever $\lambda\bar\nu\ne 1$. In particular, for $|\lambda|=1$ the restriction $h|_{H_\lambda}$ is nondegenerate, and we define
\[
  \sigma(g)=\sum_{|\lambda|=1}\lambda\cdot\sign\big(h|_{H_\lambda}\big)\in\C.
\]
\end{definition}

\begin{lemma}\label{lem:sigma}
\begin{enumerate}
\item[\textup{(a)}] If $g$ preserves a subspace $P\subseteq H$ with $P=P^\perp$, then $\sigma(g)=0$.
\item[\textup{(b)}] If $g$ preserves an isotropic subspace $S\subseteq S^\perp\subseteq H$, then $\sigma(g)=\sigma(g|_{S^\perp/S})$. Moreover, $\sigma$ is additive under orthogonal direct sums.
\item[\textup{(c)}] If $H=U_1\oplus\dots\oplus U_n$ orthogonally with $n>1$ and $g$ permutes $U_1,\dots,U_n$ in a single cycle, then $\sigma(g)=0$.
\item[\textup{(d)}] Let $g\colon S\to S$ be an orientation-preserving homeomorphism of finite order of a closed connected oriented surface $S$, with $g\ne\id_S$. Then on $H^1(S;\R)$ with the cup product form,
\begin{equation}\label{eq:lefschetz}
  \sigma(g^*)=c_0\sum_{g(y)=y}\cot(\pi\theta_y),
\end{equation}
where at each fixed point $y$ of $g$, $g$ rotates $S$ locally by $\theta_y\in(\R/\Z)\setminus\{0\}$ turns, and $c_0\in\{i,-i\}$ is a universal constant independent of $S$ and $g$.
\item[\textup{(e)}] Let $g\colon Y\to Y$ be an orientation-preserving homeomorphism of a closed oriented surface $Y$ preserving a finite family $\Gamma$ of pairwise disjoint locally flat simple closed curves. Let $Y_\Gamma$ be the closed oriented surface obtained by cutting $Y$ along $\Gamma$ and gluing disks to all resulting boundary circles, and extend $g$ across the disks by radial coning to obtain $g_\Gamma\colon Y_\Gamma\to Y_\Gamma$. Then $\sigma(g^*|_{H^1(Y;\R)})=\sigma(g_\Gamma^*|_{H^1(Y_\Gamma;\R)})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $P_\C=P\otimes_\R\C$ is $g$-invariant, $P_\C=\bigoplus_\lambda(P_\C\cap H_\lambda)$. For $|\lambda|=1$, orthogonality of generalized eigenspaces implies that $P_\C\cap H_\lambda$ equals its own $h$-annihilator in $H_\lambda$, forcing $\sign(h|_{H_\lambda})=0$.

(b) For $|\lambda|=1$, $S_\lambda=S_\C\cap H_\lambda$ is $h$-isotropic in $H_\lambda$ with $h$-annihilator $(S^\perp)_\lambda=(S^\perp)_\C\cap H_\lambda$ and quotient $((S^\perp/S)_\C)_\lambda$. Choosing a complement $U\subseteq(S^\perp)_\lambda$ to $S_\lambda$ decomposes $H_\lambda=U\oplus U^{\perp_h}$ where $S_\lambda$ is self-annihilating in $U^{\perp_h}$, so $\sign(h|_{H_\lambda})=\sign(h|_U)=\sign(h|_{((S^\perp/S)_\C)_\lambda})$. Orthogonal additivity is immediate.

(c) Indexing the cycle so that $g(U_k)=U_{k+1}$ ($k\in\Z/n\Z$), define $X\colon H_\C\to H_\C$ by multiplication by $e(k/n)$ on $(U_k)_\C$. Then $X$ is an $h$-unitary isometry satisfying $X g=e(1/n)\,g X$, so $X$ maps $H_\lambda$ $h$-isometrically onto $H_{e(-1/n)\lambda}$ for every $|\lambda|=1$. Reindexing the sum in Definition~\ref{def:sigma} gives $\sigma(g)=e(-1/n)\,\sigma(g)$, whence $\sigma(g)=0$ as $n>1$.

(d) By Ker\'ekj\'art\'o's periodic disk theorem \cite[arXiv version, Lemma~2.5 and Theorem~3.1]{CK94}, near every point of $S$ with nontrivial stabilizer in $\langle g\rangle$, that stabilizer acts up to orientation-preserving topological conjugacy as a standard cyclic group of rotations of $\C$. The local action is faithful. A periodic map fixing an open set pointwise fixes its closure locally by the same disk theorem, since a nonidentity rotation has isolated fixed points. Connectedness then gives the identity everywhere. In particular, at each fixed point $y$ of $g$, the local rotation angle $\theta_y\in(\R/\Z)\setminus\{0\}$ is well-defined, and the quotient $S/\langle g\rangle$ is a closed oriented topological surface. Choose a complex structure on the quotient, possible by the classification of closed oriented surfaces (each genus has a Riemann surface model). Pulling back its charts by $S\to S/\langle g\rangle$, taking a local $d$-th root of a centered quotient coordinate at each ramification point of index $d$, endows $S$ with a $g$-invariant complex structure compatible with its orientation, in which $g$ is a nontrivial biholomorphic automorphism with holomorphic derivative $\nu_y=e(\theta_y)\ne 1$ at each fixed point $y$. Under the Dolbeault decomposition $H^1(S;\C)=H^{1,0}(S)\oplus H^{0,1}(S)$, the Hermitian form $i\int_S\alpha\wedge\bar\beta$ is positive-definite on $H^{1,0}(S)$, negative-definite on $H^{0,1}(S)$, and orthogonal between them (up to the single universal sign relating the singular cup product to $\int_S\alpha\wedge\beta$). Because $g^*$ has finite order, it is diagonalizable and $\sigma(g^*)=\pm\big(\tr(g^*|_{H^{1,0}(S)})-\tr(g^*|_{H^{0,1}(S)})\big)$. By the holomorphic Lefschetz fixed point formula \cite[Theorem~4.12 and (4.14), p.~459]{AB68}, $1-\tr(g^*|_{H^{0,1}(S)})=\sum_{g(y)=y}(1-\nu_y)^{-1}$, and complex conjugation gives $1-\tr(g^*|_{H^{1,0}(S)})=\sum_{g(y)=y}(1-\bar\nu_y)^{-1}$. Subtracting yields
\[
  \tr(g^*|_{H^{1,0}(S)})-\tr(g^*|_{H^{0,1}(S)})
  =\sum_{g(y)=y}\Big(\frac{1}{1-\nu_y}-\frac{1}{1-\bar\nu_y}\Big)
  =i\sum_{g(y)=y}\cot(\pi\theta_y).
\]

(e) Let $S\subseteq H^1(Y;\R)$ be the isotropic subspace spanned by the Poincar\'e duals of the curves in $\Gamma$; its $\omega_Y$-annihilator is $S^\perp=\ker(H^1(Y;\R)\to H^1(\Gamma;\R))$, and $g$ preserves $S$ and $S^\perp$. Let $Y_{\mathrm{cut}}$ be $Y$ cut along $\Gamma$, with quotient map $q\colon Y_{\mathrm{cut}}\to Y$ and inclusion $j_{\mathrm{cut}}\colon Y_{\mathrm{cut}}\hookrightarrow Y_\Gamma=Y_{\mathrm{cut}}\cup D_\Gamma$. Because each disk of $D_\Gamma$ has connected boundary, the Mayer--Vietoris sequence of $Y_\Gamma=Y_{\mathrm{cut}}\cup D_\Gamma$ shows that $j_{\mathrm{cut}}^*\colon H^1(Y_\Gamma;\R)\to H^1(Y_{\mathrm{cut}};\R)$ is injective with image $\ker(H^1(Y_{\mathrm{cut}};\R)\to H^1(\partial Y_{\mathrm{cut}};\R))$. For every $u\in S^\perp$, $q^*(u)$ vanishes on $\partial Y_{\mathrm{cut}}$, defining a unique $\varphi(u)\in H^1(Y_\Gamma;\R)$ with $j_{\mathrm{cut}}^*(\varphi(u))=q^*(u)$. Equivariance $g_\Gamma^*\varphi(u)=\varphi(g^* u)$ follows from injectivity of $j_{\mathrm{cut}}^*$. Representing $u,v\in S^\perp$ by classes vanishing on a bicollar $N_\Gamma$ of $\Gamma$, excision $(Y,N_\Gamma)\leftarrow(Y_{\mathrm{cut}},\partial Y_{\mathrm{cut}})\to(Y_\Gamma,D_\Gamma)$ gives $\omega_{Y_\Gamma}(\varphi(u),\varphi(v))=\omega_Y(u,v)$. Moreover $\varphi$ is onto. Restrict a capped class to the cut surface and take the zero class on the bicollar. Their restrictions to the two ends of each bicollar agree, since the boundary circles bound the caps. Mayer--Vietoris thus gives a class on $Y$ vanishing on $\Gamma$ and mapping to the prescribed class. By surjectivity and nondegeneracy on the target, $\ker\varphi$ is exactly the radical of $S^\perp$, namely $S$. Thus $\varphi$ induces an equivariant symplectic isomorphism $S^\perp/S\xrightarrow{\sim} H^1(Y_\Gamma;\R)$, and part (b) applies.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $\pi$ be the rational partition of Section~\ref{sec:labels}. By~\eqref{eq:blocks}, every block of $\pi$ has algebraically slice connected sum; it remains to prove that every block has at most two elements and that any two-element block satisfies the stated relation on $n_i=a_ib_i$. Fix $i\in I$ such that $\{i\}$ is not a block of $\pi$. By Lemma~\ref{lem:partner}, $\eta_i\ne 0$, so $w:=z_i=(0,\kappa\eta_i)$ has exact order $\ell$ and lies in the center of $\wh G$.

\subsection*{The deck transformation}
Fix $* \in\Sigma$ and a lift $\tilde y_0\in Y$ above $*$. Because $\tau(*)=*$, the points $(\tilde y_0,0)$ and $(\tilde y_0,r)$ of $\partial W=Y\times\R$ project to the same point of $X_r$, so simple transitivity of $\wh G$ on fibers of $W\to X_r$ provides a unique $h\in\wh G$ sending $(\tilde y_0,0)$ to $(\tilde y_0,r)$; thus $h$ has height $1$ and $h_Y(\tilde y_0)=\tilde y_0$. Let $Y'\subset Y$ be the preimage of $\Sigma\cup\bigcup_{j\in I}Q_j$. Since $\tau|_{\Sigma}=\id_{\Sigma}$, $\tau|_{Q_j}$ has finite order $|n_j|$, and $Y'$ has finitely many connected components, some positive power of $h_Y$ preserves every component of $Y'$ and covers the identity on $\Sigma\cup\bigcup_{j\in I}Q_j$, hence agrees on each component of $Y'$ with an element of the finite group $G$. Consequently $h_Y|_{Y'}$ has finite order. Write this order as $\ell^k n'$ with $k\ge 0$ and $\ell\nmid n'$, set $m=\ell^{\max(k,1)}$, and define
\[
  g=w\,h^m\in\wh G,\qquad M=mr.
\]
Then $M$ is a power of $\ell$ divisible by $\ell$, $g_Y\colon Y\to Y$ covers $\tau^M$, $w$ commutes with $h$, and the order of $h_Y^m|_{Y'}$ divides $n'$. By~\eqref{eq:lagrange} and Lemma~\ref{lem:sigma}(a),
\begin{equation}\label{eq:zero}
  \sigma(g_Y^*)=0.
\end{equation}

\subsection*{Cutting and companion fibers}
Let $\Gamma\subset Y$ be the preimage of all outer collar core circles $\partial_j$ ($j\in I$) and of all inner collar core circles $\partial'_{j,q}$ ($j\in I$, $q\in\Z/a_j\Z$, including unknot companions). Because $\tau^M$ preserves every $\partial_j$ and permutes $\{\partial'_{j,q}\}_{q\in\Z/a_j\Z}$, the orientation-preserving homeomorphism $g_Y$ preserves $\Gamma$. Form $Y_\Gamma$ and $g_\Gamma$ as in Lemma~\ref{lem:sigma}(e), so $\sigma(g_\Gamma^*)=\sigma(g_Y^*)=0$.

For each $j\in I$, $\tau$ permutes the $a_j$ companion fiber pieces (each copy of the fiber of $K_j$ together with its adjacent inner half-collar) in a single cycle of length $a_j\ge 2$. Since $\ell\nmid n_j=a_jb_j$, we have $\gcd(M,a_j)=1$, so $\tau^M$ also permutes these $a_j$ pieces without fixing any of them. Because $Y_\Gamma$ is compact, its connected components lying above the companion pieces partition into finite $g_\Gamma$-cycles of lengths divisible by $a_j$ and hence strictly greater than $1$. By Lemma~\ref{lem:sigma}(c), their total contribution to $\sigma(g_\Gamma^*)$ is zero, regardless of the monodromy of $K_j$.

Every remaining connected component of $Y_\Gamma$ lies above $\Sigma$ or some $Q_j$ (together with adjacent half-collars). Orbits of length greater than one likewise contribute zero by Lemma~\ref{lem:sigma}(c). Consider a remaining component $S$ with $g_\Gamma(S)=S$. Then $S$ is the union of a $g_Y$-invariant component $S'=S\cap Y'$ of $Y'$ and, attached to each boundary circle $\tilde b$ of $S'$, a disk $D^*_{\tilde b}$ consisting of a lifted half-collar and its cap. Fixing an orientation-preserving reference homeomorphism $\psi_{\tilde b}\colon D^2\xrightarrow{\sim} D^*_{\tilde b}$ for each $\tilde b\in\pi_0(\partial S')$, define $g_S\colon S\to S$ to agree with $g_Y$ on $S'$ and to map each $D^*_{\tilde b}$ to $D^*_{g_Y(\tilde b)}$ by coning in these coordinates. Thus $r\zeta$ maps in the target chart to $r(\psi_{g_Y(\tilde b)}^{-1}\circ g_Y\circ\psi_{\tilde b})(\zeta)$ for $|\zeta|=1$. By Alexander's trick on each $D^*_{\tilde b}$, $g_\Gamma|_S$ and $g_S$ are isotopic relative to $S'$, so $g_S^*=(g_\Gamma|_S)^*$ on $H^1(S;\R)$. On $Y'$ we have $g_Y^{n'}=w_Y^{n'}$, so $w_Y^{n'}$ preserves $S'$ and hence so does $w_Y$ as $\ell\nmid n'$. Because $(g_Y|_{S'})^{n'\ell}=(w_Y|_{S'})^{n'\ell}=\id_{S'}$ and radial scaling commutes with composition, $g_S$ has finite order dividing $n'\ell$. Moreover, $(g_S)^{n'}|_{S'}=(w_Y)^{n'}|_{S'}$; since $\ell\nmid n'$ and $w\in G$ has order $\ell$, $w^{n'}\ne 1$ acts freely on $Y$, so $g_S\ne\id_S$.

\subsection*{Fixed points}
Any point $y\in S'$ fixed by $g_S$ would be fixed by $(g_S)^{n'}=w_Y^{n'}$, which is impossible because $w^{n'}\ne 1$ acts freely on $Y$; similarly, in radial coordinates on $D^*_{\tilde b}$, any non-center fixed point would project radially to a fixed point of $g_Y$ on $\tilde b\subset S'$. Hence the fixed points of $g_S$ on $S$ are precisely the centers of those disks $D^*_{\tilde b}$ whose boundary circle $\tilde b\subset\partial S'$ satisfies $g_Y(\tilde b)=\tilde b$. No circle above an inner boundary component of $Q_j$ is preserved by $g_Y$, because $\tau^M$ moves every inner boundary circle of $Q_j$. Thus $\tilde b$ must border a lifted outer collar annulus $\wt A$ above some $c_j\cap\wh F$, whose core circle $\tilde c\subset\wt A$ lies above $\partial_j$ and satisfies $g_Y(\tilde c)=\tilde c$. Then $(g_Y)^{n'}|_{\tilde b}=w_Y^{n'}|_{\tilde b}$ preserves $\tilde b$ and hence $\tilde c$; since $\langle w^{n'}\rangle=\langle w\rangle$, we obtain $w\in\Stab_G(\tilde c)$. By Lemma~\ref{lem:holonomy}, $\Stab_G(\tilde c)=\langle z_j\rangle$, which forces $z_j\ne 1$ (so $\eta_j\ne 0$) and $\eta_j\in\F_\ell^\times\eta_i$. By Lemma~\ref{lem:partner}, either $j=i$, or $\{i,j\}$ is a block of $\pi$ with $\eta_j=-\eta_i$ and $z_j=z_i^{-1}=w^{-1}$. In the latter case we call $j$ the \emph{partner} of $i$. Conversely a preserved outer core determines a preserved annulus, and both its ends are preserved individually since the collar level $s$ is preserved. This accounts for two centers, one on each side.

\subsection*{Rotation numbers}
Let $\tilde c$ be a component of the preimage of $\partial_j$ ($j=i$, or $j$ the partner of $i$) preserved by $g_Y$, inside its lifted outer collar annulus $\wt A=(\R/\Z)_{\tilde x}\times[0,1]_s$ with $x=\ell\tilde x\bmod 1$. Since $w\in\langle z_j\rangle$ preserves $\tilde c$, $h_Y^m$ also preserves $\tilde c$ and therefore preserves the component $\wt\Sigma$ of the preimage of $\Sigma$ meeting $\wt A$ at $s=0$. On $\wt\Sigma$, $h_Y^m$ covers $\tau^M|_{\Sigma}=\id_{\Sigma}$ and therefore agrees with an element of the $\ell$-group $G$; because its order on $Y'$ divides $n'$ and $\ell\nmid n'$, \emph{$h_Y^m$ is the identity on $\wt\Sigma$}. Across $\wt A$, $h_Y^m$ covers $(x,s)\mapsto(x-M g_j(s),s)$ and equals the identity at $s=0$ (where $g_j(0)=0$), so continuity forces $h_Y^m(\tilde x,s)=(\tilde x-\frac{M}{\ell}g_j(s),s)$, which at $s=1$ ($g_j(1)=1/n_j$) translates $\tilde x$ by $-M/(\ell n_j)$. Meanwhile, by Lemma~\ref{lem:holonomy}, $z_j$ translates $\tilde x$ by $\epsilon/\ell$ with $\epsilon=1$ in the stated convention, since lifting an increasing turn adds $1/\ell$ and ends at the action of $z_j$, so $w$ translates $\tilde x$ by $+\epsilon/\ell$ when $j=i$ and by $-\epsilon/\ell$ when $j$ is the partner.

With the collar orientation $dx\wedge ds=\ell\,d\tilde x\wedge ds$ of Section~\ref{sec:model}, the disk $D^*_{\tilde b_0}$ attached to $\wt\Sigma$ at $s=0$ (outward normal $-\partial_s$) has boundary orientation $d\tilde x$, whereas the disk $D^*_{\tilde b_1}$ attached to $\wt Q_j$ at $s=1$ (outward normal $+\partial_s$) has boundary orientation $-d\tilde x$. Use $+\tilde x$ and $-\tilde x$ as the respective angular coordinates on these disk boundaries in the radial extensions. By Lemma~\ref{lem:sigma}(d), the two disk centers associated to $\tilde c$ contribute $c_0\,\mathcal{T}(\epsilon,n_i)$ when $j=i$ and $c_0\,\mathcal{T}(-\epsilon,n_j)$ when $j$ is the partner, where
\begin{equation}\label{eq:T-cot}
  \mathcal{T}(\epsilon',n)=\cot\Big(\frac{\pi\epsilon'}{\ell}\Big)-\cot\pi\Big(\frac{\epsilon'}{\ell}-\frac{M}{\ell n}\Big).
\end{equation}
Neither argument of the cotangent is an integer multiple of $\pi$, because $\ell\ge 3$ is prime, $\epsilon'=\pm 1$, $\ell\mid M$, and $\ell\nmid n$.

\subsection*{Counting and conclusion}
Identify the boundary circles at $s=0$ with the corresponding outer cores at $s=1/2$ by following the lifted annuli. This bijection respects the action on circles. Every component $\wt\Sigma$ of the preimage of $\Sigma$ in $Y$ contains at least one boundary circle above the $i$-th boundary of $\Sigma$; by Lemma~\ref{lem:holonomy}, $w=z_i$ stabilizes that boundary circle and hence belongs to $\Gamma_0:=\Stab_G(\wt\Sigma)$ (and $w^{-1}=z_j\in\Gamma_0$ for any partner $j$ as well). The cover of $\Sigma$ on this component has degree $|\Gamma_0|$, since $\Gamma_0$ acts simply transitively on its fibers. Division by the circle degree $\ell$ gives the count for either label. Thus $g_Y=w_Y h_Y^m$ preserves $\wt\Sigma$ if and only if $h_Y^m$ preserves $\wt\Sigma$, in which case $h_Y^m|_{\wt\Sigma}=\id_{\wt\Sigma}$ and all $[\Gamma_0:\langle w\rangle]=|\Gamma_0|/\ell$ boundary circles of $\wt\Sigma$ above $\partial_i$---and equally many, $|\Gamma_0|/\ell$, above a partner $\partial_j$---are preserved by $g_Y$. Summing over all preserved components $\wt\Sigma$, the number $\mathcal{N}$ of preserved circles above $\partial_i$ equals the number above any partner $\partial_j$, and $\mathcal{N}\ge 1$ because $h_Y$ fixes $\tilde y_0$, whose component $\wt\Sigma_0$ is therefore preserved by $h_Y^m$ and by $g_Y$.

If $i$ had no partner, equation~\eqref{eq:zero} would read $c_0\,\mathcal{N}\,\mathcal{T}(\epsilon,n_i)=0$, so $\mathcal{T}(\epsilon,n_i)=0$. Injectivity of $\cot(\pi u)$ modulo $1$ off $\Z$ would force $\frac{M}{\ell n_i}\in\Z$, impossible because $M/\ell$ is a power of $\ell$ coprime to $n_i$ and $|n_i|\ge 2$. Therefore $i$ has a partner $j$, $\{i,j\}$ is a block of $\pi$, and~\eqref{eq:zero} gives
\[
  0=\mathcal{T}(\epsilon,n_i)+\mathcal{T}(-\epsilon,n_j)
   =\cot\pi\Big(\frac{\epsilon}{\ell}+\frac{M}{\ell n_j}\Big)
    -\cot\pi\Big(\frac{\epsilon}{\ell}-\frac{M}{\ell n_i}\Big).
\]
Hence $\frac{M}{\ell}\big(\frac{1}{n_i}+\frac{1}{n_j}\big)=\frac{(M/\ell)(n_i+n_j)}{n_in_j}\in\Z$. Since $\gcd(M/\ell,n_in_j)=1$, $n_in_j$ divides $n_i+n_j$. Thus $n_i\mid n_j$ and $n_j\mid n_i$, so either $n_j=-n_i$, or $n_j=n_i$ with $n_i^2\mid 2n_i$, which for $|n_i|\ge 2$ forces $n_i=n_j=\pm 2$.
\qed

\section{Concluding remarks}\label{sec:remarks}

\begin{remark}[Role of the integral homology of the ball]\label{rem:ball}
The disk $D_3$ for $C_{3,1}(4_1)$ constructed in Section~\ref{sec:cor} lies in a rational homology ball. The boundary knot has determinant $5$, which excludes even the singleton conclusion of Theorem~\ref{thm:main}. In the original construction the disk $D$ for $4_1$ has meridian $\mu_0=2x$ in the free quotient of its exterior's first homology, with $x$ a generator \cite[construction in Section~4]{Ka09}. Indeed, in the model of \cite[Section~2, Lemma~2.1 and Remark~2.2]{ASL23} this exterior retracts onto the quotient of the zero surgery by a free involution. This follows by removing the core disk and its tube from the attached handle, leaving a collar with one end identified by the involution. The involution acts antipodally on the belt circle, a meridian. Its quotient circle thus represents a class $x$ with $2x=\mu_0$. The image of the upstairs first homology, generated by $\mu_0$, has index two downstairs by the exact sequence of the double cover on fundamental groups followed by abelianization. Thus $x$ generates the free quotient. The interface between that exterior and $\nu(D)\setminus D_3$ is $D^2\times S^1$, the vertical boundary of the disk tube. The punctured tube has first homology generated freely by the meridian $\mu'$ of $D_3$, by excision at this proper disk in a ball. A normal fiber of $D$ over an interior point other than the origin meets the graph in three positive points. Thus the interface circle represents $3\mu'$ on this side. Mayer--Vietoris gives the relation $2x=3\mu'$ modulo the old torsion. It is primitive, so $\mu'$ is twice a generator in the free quotient for the cabled disk exterior $X$.

Use a primitive integral class on $X$ to define its connected cyclic cover. For odd primes outside a finite set $X$ has the homology of a circle over $\F_\ell$, and a loop dual to this class is a homology equivalence. The argument of Lemma~\ref{lem:finite}(a) therefore still gives finite-dimensional homology. The image of the boundary in the deck group has index two. Thus $\partial X_\infty$ consists of two disjoint copies $M_\infty^{(0)}\sqcup M_\infty^{(1)}$ exchanged by the orientation-preserving generator $t$. Use the two lifted fibers at height zero for a classifying map restricting to twice the boundary fibration. The compactly supported class $f^*[\R]$ of Lemma~\ref{lem:lagrange} kills the sum $[\wh F^{(0)}]+[\wh F^{(1)}]$ in $H_2(X_\infty;\F_\ell)$, so $(u\wedge v)(\eta^{(0)}+\eta^{(1)})=0$ for all $u,v\in A^*$, giving $\eta^{(1)}=-\eta^{(0)}$. Since $t$ sends the first lifted fiber to a parallel copy of the second with the same orientation (the height changes by one), $(\Lambda^2 T)(\eta^{(0)})=\eta^{(1)}=-\eta^{(0)}$, and because $r=\ell^a$ is odd, $(\Lambda^2 T')(\eta^{(0)})=-\eta^{(0)}$; thus $E(\eta^{(0)})=0$ and the corresponding separating curve has trivial central image in this projected construction. Here its label is that of the single capped summand, and its boundary word is the product of commutators as in Lemma~\ref{lem:holonomy}.

The proof of Theorem~\ref{thm:main} extends to any rational homology ball $B$ in which the meridian $\mu$ generates $H_1(X;\Z)/\text{torsion}\cong\Z$. Indeed $X$ has the homotopy type of a finite CW complex and $\mu\colon S^1\to X$ is a $\Q$-homology equivalence. The torsion subgroups $T_k(X)\subseteq H_k(X;\Z)$ ($k\ge 1$) are finite and nonzero for only finitely many $k$, so for $F=\Q$ and for every prime $\ell\nmid\prod_{k\ge 1}|T_k(X)|$ the meridian is an $F$-homology equivalence and $\partial X_\infty=M_\infty$ is connected. The same rational intersection argument as in Section~\ref{sec:cor} gives the zero framing. No other step requires integral acyclicity. The primitive case is complexity one in the locally flat analogue of \cite[Definition~6.1]{KP26}. Thus the odd cables of $4_1$ in Corollary~\ref{cor:rational} cannot bound such disks. The graph calculation with $3$ replaced by any odd $c\ge3$ gives $2x=c\mu'$, so the minimum positive complexity for each is exactly two. Compare the satellite construction in \cite[Lemma~6.2]{KP26}.
\end{remark}

\begin{remark}[Slice cables and scope boundaries]\label{rem:slice-sums}
For a fibered slice knot $K$, $C_{a,b}(K)\cs -T_{a,b}$ is slice. If both summands are nontrivial they form an admissible pair with products $ab,-ab$. For $|b|=1$ omit the unknot, leaving an algebraically slice singleton if nontrivial. In general Theorem~\ref{thm:main} gives no further obstruction for an algebraically slice singleton. For instance $C_{2,1}(4_1)$ is fibered with monodromy polynomial, up to a unit,
\[
  t^4-3t^2+1=(t^2+t-1)(t^2-t-1).
\]
The four roots are distinct, and no two roots of the first factor are reciprocal. Its rational kernel on first homology is an invariant plane, isotropic since the intersection pairing vanishes between eigenvectors whose eigenvalues have product different from $1$. Section~\ref{sec:labels} then gives a Seifert metabolizer. This even cable is strongly rationally slice \cite[p.~3013 and Lemma~6.2]{KP26}. Here the relation $2x=2\mu'$ makes the cable meridian primitive modulo torsion. Our argument does not decide its topological sliceness or settle \cite[Question~7]{Lee24}.
\end{remark}

\begin{remark}[Products equal to $\pm 2$]\label{rem:product-two}
For $a=2$ and $b=\pm1$, the two displacements $-1/2$ and $1/2$ agree modulo $1$. For example, if $K$ is nontrivial and fibered, the two terms of $C_{2,1}(K)\cs -C_{2,-1}(K)=C_{2,1}(K)\cs C_{2,1}(-K)$ both have product $+2$. They are nontrivial by~\eqref{eq:seifert-cable} and fiberedness. Their sum is algebraically slice by~\eqref{eq:P-knot} with unknot second companion. With opposite labels their two terms in~\eqref{eq:T-cot} cancel, since $M/\ell$ is odd. This explains the arithmetic exception without asserting geometric sliceness.
\end{remark}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}